\documentclass[11pt]{article}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,tabularx,array,enumitem}
\usepackage{xcolor,caption,placeins,etoolbox}
\usepackage{needspace,titlesec}
\newcommand{\Hdp}{(\mathrm{H}_{d,p})}
\newcommand{\Hbest}{\mathsf{H}}
\titleformat{\section}{\large\bfseries\color{linkblue}}{\thesection}{.6em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 2pt}{3pt}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}}

\usepackage{tikz}
\usepackage{pgfplots}\pgfplotsset{compat=1.18}
\newcommand{\inwords}{\par\smallskip\noindent}
\newcommand{\idea}{\par\smallskip\noindent\emph{Idea of the proof.}\enspace}
\definecolor{linkblue}{rgb}{0.08,0.18,0.48}
\definecolor{softgray}{gray}{0.945}
\definecolor{midgray}{gray}{0.62}
\definecolor{accent}{rgb}{0.70,0.22,0.12}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage{fancyhdr}
\renewcommand{\subsectionmark}[1]{}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{topsep=4pt,itemsep=2pt,leftmargin=*}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\pstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\keepstatement}{\interlinepenalty=1000 }
\AtBeginEnvironment{theorem}{\keepstatement}\AtBeginEnvironment{lemma}{\keepstatement}
\AtBeginEnvironment{proposition}{\keepstatement}\AtBeginEnvironment{corollary}{\keepstatement}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Sc}{\mathsf S}

\newcommand{\dd}{\,d}\newcommand{\eps}{\varepsilon}
\newcommand{\G}{\mathcal G}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}

\newcommand{\FF}{\mathcal F}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\Sr}{\mathsf S}
\newcommand{\N}{\mathbb N}
\newcommand{\M}{\mathsf M}
\newcommand{\Hp}{\mathsf A}
\newcommand{\Hc}{\mathcal H}

\newcommand{\gN}[1]{\left[#1\right]_{\!g}}
\newcommand{\sD}{\mathbb S^{d-1}}

\newcommand{\pj}{p_d}

\newcommand{\mysec}[2]{\section{#1}\label{#2}}
\newcommand{\lead}[1]{\subsection{#1}}

\hypersetup{pdftitle={An Intrinsic Characterization of Spherical Fourier Restriction},pdfauthor={Veli Shakhmurov and Rishad Shahmurov},pdfsubject={Fourier restriction and Banach space geometry}}
\makeatletter\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.8em}}\makeatother

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries An Intrinsic Characterization of\\[3pt] Spherical Fourier Restriction\par}
\vspace{10pt}
{\large Veli Shakhmurov\enspace and\enspace Rishad Shahmurov\par}
\vspace{6pt}
{\small 17 December 2026\par}
\end{center}
{\let\thefootnote\relax\footnote{Corresponding author: Rishad Shahmurov. Authors' addresses are at the end of the paper.}}\addtocounter{footnote}{-1}
\vspace{-6pt}\begin{abstract}
We characterize the Banach spaces for which the Stein--Tomas estimate holds with Gaussian output. At degree $n$ the normalized Hermite coefficient norm is comparable to the restriction constant on a ball of radius $\sqrt n$. An equivalent test uses a single Gaussian field on the integer lattice. In dimension three its restriction to a coordinate line gives ordinary Gaussian type. We also give formulations using fair signs and Brownian martingales and compare the condition with UMD.
\end{abstract}
\noindent{\small\textbf{Keywords.} Fourier restriction, Hermite polynomials, Gaussian norms, Banach space geometry.}

\mysec{The Stein--Tomas theorem for Banach spaces}{intro}
Let $X$ be a nonzero complex Banach space and let $\sigma$ be probability surface measure on $\sD$, $d\ge2$. For $1<p\le p_d=2(d+1)/(d+3)$, consider the restriction estimate
\begin{equation*}\tag{ST}\label{estimate}
 \big\|\widehat f|_{\sD}\big\|_{\gamma(L^2(\sigma),X)}
 \le C\|f\|_{L^p(\R^d;X)},\qquad f\in C_c^\infty(\R^d)\otimes X .
\end{equation*}
Here $\widehat f(\xi)=\int_{\R^d}e^{-iy\cdot\xi}f(y)\dd y$. If $u=\sum_j u_j x_j$ with $(u_j)$ orthonormal in $L^2(\sigma)$, we write
\[
 \G_\sigma(u):=\|u\|_{\gamma(L^2(\sigma),X)}
 =\Big(\E\Big\|\sum_j g_jx_j\Big\|_X^2\Big)^{1/2},
\]
where the $g_j$ are independent standard circular complex Gaussians. For Hilbert spaces this is the $L^2(\sigma;X)$ norm, and \eqref{estimate} follows from scalar Stein--Tomas \cite{Stein,Tomas} and Minkowski's inequality.

The Hermite condition \eqref{Htest} is defined in \hyperref[def:hermite]{Section~\ref*{def:hermite} on page~\pageref*{def:hermite}}. It tests the norms of finite linear combinations of vectors in $X$.

\begin{theorem}\label{start}
The $X$-valued Stein--Tomas estimate \eqref{estimate} holds if and only if $X$ satisfies \eqref{Htest}.
\end{theorem}

The following corollary gives the vector-valued form of the classical Stein--Tomas theorem.
\begin{corollary}\label{endpoint}
At the critical exponent $p=p_d$, \eqref{estimate} holds if and only if $X$ satisfies $(\mathrm H_{d,p_d})$ on odd degrees. In particular, for $d=3$,
\[
 \big\|\widehat f|_{\sph}\big\|_{\gamma(L^2(\sigma),X)}
 \le C_X\|f\|_{L^{4/3}(\R^3;X)}
 \quad\Longleftrightarrow\quad X\text{ satisfies \hyperref[Hthree]{\textup{(H)}}},
\]
where the inequality is required for all $f\in C_c^\infty(\R^3)\otimes X$ and \textup{(H)} denotes $(\mathrm H_{3,4/3})$.
\end{corollary}
\begin{proof}
By Theorem~\ref{local} and the deduction in Section~\ref{sec:comparison}, any unbounded set of degrees suffices. At $p=p_d$ one has $p_d'=2(d+1)/(d-1)$, so the power of $n$ in \eqref{Htest} is $-1/(2(d+1))$. For $d=3$ the polynomials are evaluated at $G/2$ and the required decay is $n^{-1/8}$.
\end{proof}

\noindent\textbf{From coefficients to geometry.}
Section~\ref{def:hermite} gives two ways to read \eqref{Hthree}. The test by correlated Gaussian sums \eqref{gridtest} makes the link with type explicit. Section~\ref{geometry:examples} gives examples. Theorem~\ref{local} compares degree $n$ with radius $\sqrt n$. Sections~\ref{polarproof} and~\ref{locproof} prove it. Proposition~\ref{sign} permits fair signs on odd degrees.

\clearpage
\mysec{Definitions, notation and Banach space geometry}{norms}
\lead{The Hermite condition}\label{def:hermite}
Let $d\ge2$, $1<p\le2$ and $p'=p/(p-1)$. Let $G$ have standard Gaussian law $\gamma_d$ on $\R^d$. For $\alpha\in\N_0^d$ put $|\alpha|=\sum_j\alpha_j$ and $h_\alpha(y)=\prod_j h_{\alpha_j}(y_j)$, using the normalized probabilists' Hermite polynomials $h_0=1$, $h_1(t)=t$, $h_2(t)=(t^2-1)/\sqrt2$, and so on. The $g_\alpha$ are independent standard circular Gaussians, independent of $G$.

\begin{definition}
A Banach space $X$ satisfies $\Hdp$ if there is a constant $C$ such that, for every $n\ge1$ and every simple function $F:\R^d\to X$,
\begin{equation*}\tag{$\mathrm H_{d,p}$}\label{Htest}
 \left(\E_g\left\|\sum_{|\alpha|=n}g_\alpha\,
 \E_G\!\left[h_\alpha(G/\sqrt{p'})F(G)\right]\right\|_X^2\right)^{1/2}
 \le C\, n^{(d-2)/4-d/(2p')}\,\|F(G)\|_{L^p(X)}
\end{equation*}
We denote the least such $C$ by $\Hbest_{d,p}(X)$ and the class of spaces satisfying \eqref{Htest} by $\Hc_{d,p}$. We write $\Hc=\Hc_{3,4/3}$.
\end{definition}

\noindent\textbf{At the endpoint in dimension three,} pair $F(G)$ with each of the $\binom{n+2}{2}$ polynomials of degree $n$ at $G/2$, then randomize the resulting vectors. Condition (H) reads
\begin{equation*}\tag{H}\label{Hthree}
 \left(\E_g\left\|\sum_{|\alpha|=n}g_\alpha\,
 \E_G[h_\alpha(G/2)F(G)]\right\|_X^2\right)^{1/2}
 \le C n^{-1/8}\|F(G)\|_{L^{4/3}(X)} .
\end{equation*}

\smallskip\noindent\textbf{An equivalent Gaussian test.}
Let $(Z_k)_{k\in\Z^3}$ be a centred circular Gaussian field with
\[
 \E Z_k\overline{Z_l}=\frac{\sin(\pi|k-l|)}{\pi|k-l|}\quad(k\ne l),\qquad \E|Z_k|^2=1 .
\]
By Proposition~\ref{lattice}, \eqref{Hthree} is equivalent to the following bound for all finitely supported $(x_k)$ in $X$.
\begin{equation*}\tag{G}\label{gridtest}
 \left(\E\left\|\sum_{k\in\Z^3} Z_k x_k\right\|_X^2\right)^{1/2}
 \le C\left(\sum_{k\in\Z^3}\|x_k\|_X^{4/3}\right)^{3/4}.
\end{equation*}
Along a coordinate line the covariances vanish off the diagonal, so the variables are independent. On that line \eqref{gridtest} is exactly Gaussian type $4/3$. The full test uses the entire lattice.

\smallskip\noindent\textbf{Why the condition is intrinsic.}
For a finite measurable partition $(B_j)_{j=1}^m$ of $\R^d$ put
\[
 w_j=\gamma_d(B_j),\qquad
 a_{\alpha j}=\int_{B_j} h_\alpha(y/\sqrt{p'})\dd\gamma_d(y).
\]
Taking $F=\sum_j\one_{B_j}x_j$ in \eqref{Htest} gives an equivalent inequality for arbitrary $x_1,\ldots,x_m\in X$,
\[
 \left(\E_g\left\|\sum_{j=1}^m
    \left(\sum_{|\alpha|=n}g_\alpha a_{\alpha j}\right)x_j\right\|_X^2\right)^{1/2}
 \le C\,n^{(d-2)/4-d/(2p')}
       \left(\sum_{j=1}^m w_j\|x_j\|_X^p\right)^{1/p}.
\]
The scalar coefficients are fixed. Only norms of finite sums depend on $X$. Every simple function has this form and takes values in a finite-dimensional subspace, so
\[
 \Hbest_{d,p}(X)=\sup_{\substack{E\subset X\\ \dim E<\infty}}\Hbest_{d,p}(E).
\]
If $T:X\to Y$ is an isomorphism onto its image, test the vectors $Tx_j$ in $Y$ and apply $T^{-1}$ to their sum. Thus $\Hbest_{d,p}(X)\le\|T^{-1}\|\|T\|\,\Hbest_{d,p}(Y)$. The condition is intrinsic to $X$.

\clearpage
\lead{Notation}\label{appNot}
The constants in $\lesssim_{d,p}$ and $\asymp_{d,p}$ depend only on $d,p$. They are uniform in the space and the scale.
\begin{center}
\begingroup\small\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}Y>{\raggedright\arraybackslash}p{.15\linewidth}@{}}
\toprule
Symbol & Meaning & Defined in\\
\midrule
$\sigma$, $\widehat f$, $p_d$ & surface probability, Fourier transform, critical exponent & \S\ref{intro}\\
$\Hdp$, (H) & Hermite tests in general and at $(3,4/3)$ & \S\ref{def:hermite}\\
$\Hc_{d,p}$, $\Hbest_{d,p}(X)$ & Hermite class and best constant in \eqref{Htest} & \S\ref{def:hermite}\\
$\G_\mu(u)$, $\gN{y}$ & Gaussian norm of a tensor or a finite list & \S\ref{sec:gauss}\\
$[y]_\delta$, $[y]_\R$ & list norms for real signs and real Gaussians & \S\ref{signs}\\
$S_R=\Sr_{d,p}(R;X)$ & restriction constant on $B(0,R)$ & \S\ref{sec:restriction}\\
$S_\infty=\Sc_{d,p}(X)$ & global constant, written $\Sc(X)$ at $(3,4/3)$ & \S\ref{sec:restriction}\\
$h_\alpha$, $c_\alpha(F)$ & Hermite polynomial and dilated coefficient & \S\ref{sec:comparison}\\
$\M_{d,p,n}(X)$ & norm of the degree-$n$ coefficient map & \S\ref{sec:comparison}\\
$\Hp_{d,p,n}(X)$ & normalized constant $n^{d/(2p')-(d-2)/4}\M_{d,p,n}(X)$ & \eqref{defA}\\
$A_n$, $D_{d,p}$, $b_n$ & coefficient operator and its constants & \S\ref{polarproof}\\
$m_n$, $T_n$, $\rho_n$ & spherical moment, angular operator and radial law & \S\ref{polarproof}\\
$S^\pm$ & even and odd restriction constants & \S\ref{limits}\\
\bottomrule
\end{tabularx}
\endgroup
\end{center}

\lead{Gaussian norms}\label{sec:gauss}
A standard circular Gaussian is $g=(N+iN')/\sqrt2$, where $N,N'$ are independent real standard normals. Thus $\E|g|^2=1$. A \emph{finite tensor} is a sum $u=\sum_{j=1}^b u_jx_j$ of scalar functions times vectors in $X$. Such tensors with $L^p$ components are dense in $L^p(\R^d;X)$, so estimates on them extend by continuity.

Let $\mu$ be a $\sigma$-finite measure and $u=\sum_{j=1}^b u_jx_j$ a finite tensor with $u_j\in L^2(\mu)$. Its \emph{Gram matrix} is $\Gamma(u)=\big(\int u_j\overline{u_l}\dd\mu\big)_{j,l=1}^b$. Let $W=(W_1,\dots,W_b)$ be a centred circular complex Gaussian vector with covariance $\Gamma(u)$, that is, $\E W_j\overline{W_l}=\Gamma(u)_{jl}$ and $\E W_jW_l=0$, and put
\[
 \G_\mu(u)=\Big(\E\Big\|\sum_{j=1}^b W_jx_j\Big\|^2\Big)^{1/2}.
\]
This is the $\gamma$-radonifying norm $\|u\|_{\gamma(L^2(\mu),X)}$ \cite{vN}, identifying $u$ with the operator $h\mapsto\int h\,u\dd\mu$. For counting measure a tensor is a finite list $y=(y_k)$, and we write $\gN{y}=(\E\|\sum_k g_ky_k\|^2)^{1/2}$. We record the facts used in the proofs.
\begin{enumerate}[label=(G\arabic*),start=0,leftmargin=*]
\item \emph{The norm depends only on $u$.} Let $e_1,\dots,e_m$ be an orthonormal basis of the span of $u_1,\dots,u_b$, and put $z_i=\sum_j\ip{u_j}{e_i}x_j$, so that $u=\sum_ie_iz_i$. With independent standard circular Gaussians $g_i$, the vector $W_j=\sum_i\ip{u_j}{e_i}g_i$ has covariance $\Gamma(u)$, and $\sum_jW_jx_j=\sum_ig_iz_i$. The law of a circular Gaussian vector is determined by its covariance, so $\G_\mu(u)=\gN{z}$. The vectors $z_i=\int u\,\overline{e_i}\dd\mu$ depend only on $u$ and the basis, and a change of orthonormal basis replaces $(g_i)$ by a unitary transform with the same law. For two representations take a basis of the joint span of both lists of scalar functions.
\item \emph{Hilbert spaces.} If $X$ is a Hilbert space, independence gives $\gN{z}^2=\sum_i\|z_i\|^2=\int\|u\|^2\dd\mu$. Thus $\G_\mu$ is the norm of $L^2(\mu;X)$.
\item \emph{Domination.} Let $v=\sum_jv_jx_j$ with $v_j\in L^2(\nu)$ and the same vectors $x_j$. If $\|\sum_jc_jv_j\|_{L^2(\nu)}\le K\|\sum_jc_ju_j\|_{L^2(\mu)}$ for all $c\in\C^b$, then $\G_\nu(v)\le K\,\G_\mu(u)$. Indeed, the hypothesis says that $K^2\Gamma(u)-\Gamma(v)$ is positive semidefinite. Let $W$ have covariance $\Gamma(v)$, and let $W'$ be independent of $W$ with covariance $K^2\Gamma(u)-\Gamma(v)$. Then $W+W'$ has covariance $K^2\Gamma(u)$. Since $\E[W'\mid W]=0$, Jensen's inequality gives $\E\|\sum_jW_jx_j\|^2\le\E\|\sum_j(W_j+W'_j)x_j\|^2=K^2\G_\mu(u)^2$. In particular, a bounded operator $T:L^2(\mu)\to L^2(\nu)$ applied to the components satisfies $\G_\nu(Tu)\le\|T\|\,\G_\mu(u)$. Multiplication by a bounded function $m$ costs at most $\|m\|_\infty$, and orthogonal projections cost nothing.
\item \emph{Triangle inequality and rank one.} Expanding $u$ and $v$ in a common orthonormal basis and using the triangle inequality in $L^2(\Omega;X)$ gives $\G_\mu(u+v)\le\G_\mu(u)+\G_\mu(v)$. For a single term, $\G_\mu(ux)=\|u\|_{L^2(\mu)}\|x\|$, hence $\G_\mu(u)\le\sum_j\|u_j\|_{L^2(\mu)}\|x_j\|$.
\item \emph{Integrals and the trivial bound.} By (G3), for fixed vectors $x_1,\dots,x_b$ the map $(u_j)_j\mapsto\G_\mu(\sum_ju_jx_j)$ is a continuous seminorm on $L^2(\mu)^b$. Consequently $\G_\mu\big(\int u(s)\dd\tau(s)\big)\le\int\G_\mu(u(s))\dd\tau(s)$ for every Bochner integrable family $s\mapsto u(s)\in L^2(\mu)^b$. For example, let $f=\sum_jf_jx_j$ with $f_j\in L^1(\R^d)$. On $\sD$ we have $\widehat f=\int e_y\,f(y)\dd y$, where $e_y(\omega)=e^{-iy\cdot\omega}$ has norm one in $L^2(\sigma)$. Therefore
\begin{equation}\label{trivial}
 \G_\sigma(\widehat f|_{\sD})\le\int_{\R^d}\|f(y)\|\dd y=\|f\|_{L^1(\R^d;X)}.
\end{equation}
\item \emph{Continuity in the covariance.} Suppose that tensors $u^{(k)}=\sum_ju^{(k)}_jx_j$, with fixed vectors $x_j$, have Gram matrices $\Gamma_k\to\Gamma$. Then $\G(u^{(k)})\to(\E\|\sum_jW_jx_j\|^2)^{1/2}$, where $W$ has covariance $\Gamma$. Indeed, $\Gamma_k^{1/2}g$ has covariance $\Gamma_k$ for a standard circular Gaussian vector $g$, and the positive square root is continuous on positive semidefinite matrices.
\end{enumerate}

\lead{Restriction constants}\label{sec:restriction}
We use $\widehat f(\xi)=\int e^{-iy\cdot\xi}f(y)\dd y$ and the rotation-invariant probability measure $\sigma$ on $\sD$. For $0<R<\infty$ let
\[
 S_R=\Sr_{d,p}(R;X)=\sup\frac{\G_\sigma(\widehat f|_{\sD})}{\|f\|_{L^p(\R^d;X)}},\qquad S_\infty=\sup_{R>0}S_R,
\]
where the supremum is over nonzero finite tensors $f$ whose components lie in $L^p(\R^d)$ and vanish outside the ball $B(0,R)$. By Hölder's inequality and \eqref{trivial},
\begin{equation}\label{finiteR}
 S_R\le|B(0,R)|^{1/p'}<\infty\qquad\text{for every }X\text{ and every }R<\infty .
\end{equation}
Thus a failure of restriction can only appear as growth of $S_R$ as $R\to\infty$. The same bound shows that the quotient defining $S_R$ is continuous in $f$ for the norm of $L^p$. Hence the supremum does not change if only smooth tensors are used. We abbreviate $S_\infty$ to $\Sc_{d,p}(X)$. It is the norm of the restriction operator $L^p(\R^d;X)\to\gamma(L^2(\sD,\sigma),X)$, and we write $\Sc(X)=\Sc_{3,4/3}(X)$.

We shall use three elementary properties. Let $R>0$.
\begin{enumerate}[label=(R\arabic*),leftmargin=*]
\item \emph{Monotonicity and translation.} $S_R$ increases with $R$. If $f$ vanishes outside a ball $B(c,R)$ with any centre $c$, then $\G_\sigma(\widehat f)\le S_R\|f\|_p$. Indeed, translation multiplies $\widehat f$ by the unimodular function $e^{-ic\cdot\omega}$, and (G2) applies.
\item \emph{Covering.} For $R\ge1$ and $b\ge1$,
\begin{equation}\label{cover}
 S_R\ge c_d>0,\qquad S_{bR}\le C_d\,b^{d/p'}S_R .
\end{equation}
For the first bound, let $\psi\ge0$ be a fixed smooth function supported in $B(0,1/2)$ with $\int\psi=1$, and let $x$ be a unit vector. On $\sD$ we have $|\widehat\psi(\omega)-1|\le\int|y|\psi(y)\dd y\le1/2$, so $\G_\sigma(\widehat\psi\,x)=\|\widehat\psi\|_{L^2(\sigma)}\ge1/2$, while $\|\psi x\|_p\le\max\{1,\|\psi\|_\infty\}$. For the second bound, consider the cubes of side $R/\sqrt d$ of a lattice that meet $B(0,bR)$. There are at most $N\le(2b\sqrt d+2)^d\le(4\sqrt d\,b)^d$ of them, and each has diameter $R$, so it lies in a ball of radius $R$. Split $f=\sum_kf_k$ along these cubes. By (R1), the triangle inequality and Hölder's inequality for sums,
\[
 \G_\sigma(\widehat f)\le S_R\sum_{k=1}^N\|f_k\|_p\le S_RN^{1/p'}\Big(\sum_k\|f_k\|_p^p\Big)^{1/p}=S_RN^{1/p'}\|f\|_p .
\]
The covering bound holds for every $R>0$. Only the lower bound uses $R\ge1$.
\item \emph{Dilation.} Let $f$ vanish outside $B(0,R)$ and $s>0$. Then $\widehat f(s\,\cdot)$ is the Fourier transform of $f_{(s)}=s^{-d}f(\cdot/s)$, which vanishes outside $B(0,sR)$ and has $\|f_{(s)}\|_p=s^{-d/p'}\|f\|_p$. Hence
\begin{equation}\label{dil}
 \G_\sigma(\widehat f(s\,\cdot))\le s^{-d/p'}S_{sR}\|f\|_p .
\end{equation}
\end{enumerate}

\lead{Hermite coefficients and the local comparison}\label{sec:comparison}
Let $G,H$ be independent standard real Gaussian vectors in $\R^d$, and let $g_\alpha$ be independent standard circular complex Gaussians, with $\E|g_\alpha|^2=1$. Set
\[
 c_\alpha(F)=\E_{G,H}\!\left[\frac{(G/\sqrt{p'}+iH)^\alpha}{\sqrt{\alpha!}} F(G)\right],
 \qquad
 \M_{d,p,n}(X)=\sup_{\|F(G)\|_p\le1}
 \left(\E_g\left\|\sum_{|\alpha|=n}g_\alpha c_\alpha(F)\right\|^2\right)^{1/2},
\]
where the supremum is over $F\in L^p(\gamma_d;X)$. Only $G$ enters $F$. We randomize the coefficients after integrating out $G$ and $H$.

Write $\phi(y)=(2\pi)^{-d/2}e^{-|y|^2/2}$. Multi-index powers and factorials are products over coordinates. The normalized probabilists' Hermite polynomials are given by
\[
 h_\alpha(y)\phi(y)=(-1)^{|\alpha|}\partial^\alpha\phi(y)/\sqrt{\alpha!}.
\]
Taylor expansion of $\phi(y-u)$ for real $u$, followed by analytic continuation, gives
\begin{equation}\label{genfun}
 \sum_\alpha h_\alpha(y)\frac{u^\alpha}{\sqrt{\alpha!}}=e^{u\cdot y-u\cdot u/2},\qquad u\in\C^d,\quad u\cdot u=\sum_j u_j^2 .
\end{equation}
It shows that $h_\alpha$ is the product of the one-variable polynomials $h_{\alpha_i}$ of Section~\ref{def:hermite}. For $u\in\R^d$ we also have $\E_He^{u\cdot(y+iH)}=e^{u\cdot y-|u|^2/2}$. Comparing the coefficients of $u^\alpha$ gives $\E_H(y+iH)^\alpha=\sqrt{\alpha!}\,h_\alpha(y)$, and therefore
\[
 c_\alpha(F)=\E_G\big[h_\alpha(G/\sqrt{p'})F(G)\big].
\]
For example, $h_{(2,0,\ldots,0)}(y)=(y_1^2-1)/\sqrt2$. Averaging the homogeneous power $(G/\sqrt{p'}+iH)^\alpha$ over $H$ introduces lower-degree terms. Allowing $F$ to depend on $H$ would change the test.

We use the normalized constants
\begin{equation}\label{defA}
 \Hp_{d,p,n}(X)=n^{d/(2p')-(d-2)/4}\M_{d,p,n}(X),\qquad n=1,2,\ldots .
\end{equation}
The power of $n$ makes the scalar constants $\Hp_{d,p,n}(\C)$ bounded above and below in the Stein--Tomas range (Section~\ref{limits}).

\begin{theorem}\label{local}
For every $d\ge2$, $1<p\le2$, every $X$ and each $n\ge1$,
\[
 \boxed{\quad \Hp_{d,p,n}(X)\asymp_{d,p}\Sr_{d,p}(\sqrt n;X).\quad}
\]
\end{theorem}
\inwords Each degree measures a local restriction constant. The companion paper \cite{II} uses this to construct spaces with prescribed growth.

\begin{proof}[Proof of Theorem~\ref{start} from Theorem~\ref{local}]
For each fixed degree the coefficients are continuous on $L^p(\gamma_d;X)$ by Hölder's inequality, since each polynomial belongs to $L^{p'}(\gamma_d)$. Simple functions are dense. Thus $\Hbest_{d,p}(X)=\sup_{n\ge1}\Hp_{d,p,n}(X)$. For every unbounded set $I\subset\N$, monotonicity gives $\sup_{n\in I}S_{\sqrt n}=S_\infty$. Applying Theorem~\ref{local} on $I$ and on $\N$ gives
\[
 \Sc_{d,p}(X)=S_\infty\asymp_{d,p}\sup_{n\in I}\Hp_{d,p,n}(X)
 \asymp_{d,p}\Hbest_{d,p}(X).
\]
This proves the equivalence. Either parity alone suffices. If restriction fails, $\Hp_{d,p,n}(X)\to\infty$ by the lower bound in Theorem~\ref{local}.
\end{proof}

\lead{Terminology from Banach space theory}\label{hermite}
\begin{description}[leftmargin=0pt,itemsep=3pt]
\item[Type and cotype.] A space $X$ has Gaussian type $q\in[1,2]$ if $\gN{(x_j)}\le C(\sum_j\|x_j\|^q)^{1/q}$ for all finite lists, and cotype $q\in[2,\infty)$ if $(\sum_j\|x_j\|^q)^{1/q}\le C\gN{(x_j)}$. Every space has type one. Hilbert spaces have type and cotype two, and $L^s$ with $1\le s<\infty$ has type $\min(s,2)$ and cotype $\max(s,2)$ \cite{HNVW2}. The optimal type is the supremum of the type exponents. It is attained if $X$ has type equal to this supremum.
\item[K-convexity.] $X$ is K-convex if the scalar orthogonal projection onto the span of independent standard real Gaussians extends componentwise to a bounded projection on $L^2(\Omega;X)$, uniformly in their number. By Pisier's theorem this holds if and only if $X$ has Gaussian type greater than one \cite{HNVW2}.
\item[UMD.] $X$ is a UMD space if signed sums of martingale differences with values in $X$ are bounded in $L^r(X)$ by the unsigned sums, for some, equivalently every, $1<r<\infty$. Hilbert spaces, $L^s$ and the Schatten classes $S^s$ with $1<s<\infty$ are UMD, whereas infinite-dimensional $L^1$ spaces fail UMD. UMD spaces are reflexive \cite{HNVW1}.

\item[Other exponents.] Martingale type $s$ bounds the $L^s(X)$ norm of a finite martingale difference sum by a constant times the $\ell^s$ norm of the individual $L^s(X)$ norms. Martingale cotype reverses this inequality. Fourier type $s$ means that the Fourier transform maps $L^s(\R;X)$ boundedly into $L^{s'}(\R;X)$.
\item[Finite representability.] $X$ is finitely representable in $Y$ if for every finite-dimensional subspace $E$ of $X$ and every $\eps>0$ there is an isomorphism $T$ of $E$ onto a subspace of $Y$ with $\|T\|\|T^{-1}\|\le1+\eps$. Every Hilbert space is finitely representable in $\ell^2$.
\item[Schatten and Lorentz spaces.] The Schatten class $S^a$ consists of the operators on $\ell^2$ whose singular values lie in $\ell^a$, with the $\ell^a$ norm of the singular values. For $1<s<\infty$ and $1\le q<\infty$, an equivalent expression for the norm on $\ell^{s,q}$ is $(\sum_kk^{q/s-1}(x_k^*)^q)^{1/q}$, where $x^*$ is the decreasing rearrangement of $|x|$. Thus $\ell^{s,s}=\ell^s$.
\end{description}

\Needspace{11\baselineskip}
\lead{Permanence properties}\label{sec:permanence}
By Theorem~\ref{local}, $\Hbest_{d,p}(X)\asymp_{d,p}\Sc_{d,p}(X)$ for $1<p\le2$. We can therefore use either constant to test membership in $\Hc_{d,p}$.
\begin{proposition}\label{perm}
Let $X$ and $Y$ be Banach spaces.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $T$ is an isomorphism from $X$ onto a subspace of $Y$, then $\Sc_{d,p}(X)\le\|T\|\|T^{-1}\|\,\Sc_{d,p}(Y)$. In particular $\Hc_{d,p}$ is stable under isomorphisms and closed subspaces.
\item If $Z$ is a closed subspace of $X$, then $\Sc_{d,p}(X/Z)\le\Sc_{d,p}(X)$.
\item If $X$ is finitely representable in $Y$, then $\Sc_{d,p}(X)\le\Sc_{d,p}(Y)$. Moreover $\Sc_{d,p}(X)$ is the supremum of $\Sc_{d,p}(E)$ over the finite-dimensional subspaces $E$ of $X$.
\item If $p\le q<\infty$ and $\mu$ is $\sigma$-finite, then $\Sc_{d,p}(L^q(\mu;X))\le K_q\Sc_{d,p}(X)$, where $K_q$ depends only on $q$. The same holds for $\ell^q$-sums $(\bigoplus_kX_k)_{\ell^q}$, with $\sup_k\Sc_{d,p}(X_k)$ on the right.
\item If $1<r\le p$, then $\Sc_{d,r}(X)\le\Sc_{d,p}(X)^\theta$, where $1/r=1-\theta+\theta/p$. Hence $\Hc_{d,p}\subset\Hc_{d,r}$.
\end{enumerate}
\end{proposition}
\begin{proof}
By the definition of the restriction constant we may use boundedly supported tensors throughout. For a zero quotient take its restriction constant to be zero.

(a) Let $f=\sum_jf_jx_j$ be a finite tensor in $L^p(\R^d;X)$, and put $Tf=\sum_jf_jTx_j$. The Gaussian sums satisfy $\sum_jW_jx_j=T^{-1}\sum_jW_jTx_j$, so
\[
 \G^X_\sigma(\widehat f)\le\|T^{-1}\|\,\G^Y_\sigma(\widehat{Tf})\le\|T^{-1}\|\,\Sc_{d,p}(Y)\|Tf\|_p\le\|T^{-1}\|\|T\|\,\Sc_{d,p}(Y)\|f\|_p .
\]
(b) Let $\pi:X\to X/Z$ be the quotient map and $\eps>0$. Let $f=\sum_k\one_{E_k}\xi_k$ be a simple tensor with disjoint sets $E_k$ of finite measure. Choose $x_k$ with $\pi x_k=\xi_k$ and $\|x_k\|\le(1+\eps)\|\xi_k\|$, and put $\tilde f=\sum_k\one_{E_k}x_k$. Then $\pi\tilde f=f$ and $\|\tilde f\|_p\le(1+\eps)\|f\|_p$. Since $\pi$ is a contraction, $\G^{X/Z}_\sigma(\widehat f)\le\G^X_\sigma(\widehat{\tilde f})\le(1+\eps)\Sc_{d,p}(X)\|f\|_p$. Simple tensors are dense, which proves the claim.

(c) A finite tensor takes values in a finite-dimensional subspace $E$ of $X$, and its Gaussian norm is the same in $E$ and in $X$. This gives the second statement. For every $\eps>0$ there is an isomorphism $T$ of $E$ onto a subspace of $Y$ with $\|T\|\|T^{-1}\|\le1+\eps$, and (a) gives the first.

(d) Let $Z=L^q(\mu;X)$ and let $f=\sum_jf_jz_j$ be a finite tensor in $L^p(\R^d;Z)$. For $\mu$-almost every $s$, $f(\cdot)(s)=\sum_jf_jz_j(s)$ is a finite tensor in $L^p(\R^d;X)$ with the same scalar components. The Kahane--Khintchine inequalities for Gaussian sums \cite{HNVW2} compare the second and the $q$-th moments. Together with Fubini's theorem and the definition of $\Sc_{d,p}(X)$ they give
\begin{align*}
 \G^Z_\sigma(\widehat f)&\le K_q\Big(\int\E\Big\|\sum_jW_jz_j(s)\Big\|^q\dd\mu(s)\Big)^{1/q}\\
 &\le K'_q\Big(\int\G^X_\sigma\big(\widehat{f(\cdot)(s)}\big)^q\dd\mu(s)\Big)^{1/q}\\
 &\le K'_q\,\Sc_{d,p}(X)\Big(\int\|f(\cdot)(s)\|_{L^p(\R^d;X)}^q\dd\mu(s)\Big)^{1/q}.
\end{align*}
Since $q\ge p$, Minkowski's integral inequality bounds the last factor by $\|f\|_{L^p(\R^d;Z)}$. Sums are treated in the same way.

(e) The case $r=p$ is immediate, as is the case $\Sc_{d,p}(X)=\infty$. Otherwise the restriction map $f\mapsto\widehat f|_{\sD}$ is bounded from $L^1(\R^d;X)$ to $\gamma(L^2(\sigma),X)$ with norm at most one, by \eqref{trivial}, and from $L^p(\R^d;X)$ with norm $\Sc_{d,p}(X)$. The claim follows from the complex interpolation identity $[L^1(\R^d;X),L^p(\R^d;X)]_\theta=L^r(\R^d;X)$ and the interpolation theorem for the complex method \cite[Sections~4.1 and 5.1]{BL}.
\end{proof}

\Needspace{9\baselineskip}
\lead{Type, cotype and K-convexity}
Membership in $\Hc_{d,p}$ forces Gaussian type $p$. For $p=\pj$ this is also proved in \cite{SS}. The following argument works for every $1<p\le2$.
\begin{proposition}\label{typeprop}
If $X\in\Hc_{d,p}$, then $X$ has Gaussian type $p$ with constant at most $C_d\,\Sc_{d,p}(X)$. Consequently $X$ is K-convex and has finite cotype.
\end{proposition}
\begin{proof}
Let $x_1,\dots,x_N\in X$, let $\psi$ be the function used in (R2), so that $|\widehat\psi|\ge1/2$ on $\sD$, and let $D\ge1$. Put $f=\sum_{k=1}^N\psi(\cdot-kDe_1)x_k$. The translates have disjoint supports, so $\|f\|_p=\|\psi\|_p(\sum_k\|x_k\|^p)^{1/p}$. The components of $\widehat f$ are $e^{-ikD\omega_1}\widehat\psi$, with Gram matrix
\[
 \Gamma_{kl}=\int e^{-i(k-l)D\omega_1}|\widehat\psi(\omega)|^2\dd\sigma(\omega).
\]
The diagonal entries equal $\kappa^2=\|\widehat\psi\|_{L^2(\sigma)}^2\ge1/4$. The image of $|\widehat\psi|^2\dd\sigma$ under $\omega\mapsto\omega_1$ has an integrable density, since $|\widehat\psi|$ is bounded and the image of $\sigma$ has density $c_d(1-s^2)^{(d-3)/2}$ on $(-1,1)$. Thus the Riemann--Lebesgue lemma sends the off-diagonal entries to zero as $D\to\infty$. Choose $D$ with $|\Gamma_{kl}|\le\kappa^2/(2N)$ for $k\ne l$. Then $\Gamma\ge(\kappa^2/2)I$ by Schur's test, and (G2), comparing with the list $(\kappa x_k/\sqrt2)_k$, gives
\[
 \frac{\kappa}{\sqrt2}\gN{(x_k)}\le\G_\sigma(\widehat f)\le\Sc_{d,p}(X)\,\|\psi\|_p\Big(\sum_k\|x_k\|^p\Big)^{1/p}.
\]
This is Gaussian type $p$ with constant $2\sqrt2\,\|\psi\|_p\Sc_{d,p}(X)$. Since $p>1$, $X$ has nontrivial type. Hence $X$ is K-convex by Pisier's theorem, and it has finite cotype by the Maurey--Pisier theorem \cite[Chapter~7]{HNVW2}.
\end{proof}

\lead{Examples and comparison with classical properties}\label{geometry:examples}
Every nonzero space contains $\C$, and $\Sc_{d,p}(\C)=\infty$ for $p>\pj$ \cite{Stein,Tomas}. By Proposition~\ref{perm}(a), the class $\Hc_{d,p}$ therefore contains no nonzero space when $p>\pj$. The next example lists the spaces for which membership is known in the remaining range. Parts (iii) and (iv) rely on the companion papers \cite{Sch,Lor}.
\begin{example}\label{examples}
Let $1<p\le\pj$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every Hilbert space and every finite-dimensional space belongs to $\Hc_{d,p}$.
\item Let $\mu$ be $\sigma$-finite with $L^s(\mu)$ infinite-dimensional, where $1\le s\le\infty$. Then $L^s(\mu)\in\Hc_{d,p}$ if and only if $p\le s<\infty$. More generally, $L^s(\mu;X)\in\Hc_{d,p}$ whenever $X\in\Hc_{d,p}$ and $p\le s<\infty$.
\item For $d=3$ and $1<a<\infty$, the Schatten class $S^a$ belongs to $\Hc_{3,p}$ if and only if $p\le a$.
\item For $d=3$, $p=4/3$ and $1\le q<\infty$, the Lorentz sequence space $\ell^{4/3,q}$ belongs to $\Hc$ if and only if $q=4/3$.
\end{enumerate}
\end{example}
\begin{proof}[Justification]
(i) For scalars, $\Sc_{d,p}(\C)<\infty$ is the Stein--Tomas theorem \cite{Stein,Tomas}. By Proposition~\ref{perm}(d), $\ell^2=L^2(\N)$ belongs to $\Hc_{d,p}$, and every Hilbert space is finitely representable in $\ell^2$. A space of dimension $N$ is at Banach--Mazur distance at most $\sqrt N$ from $\ell^2_N$ by John's theorem, so Proposition~\ref{perm}(a) applies.

(ii) The positive part is Proposition~\ref{perm}(d), with $X=\C$ for the first statement. If $s<p$, then $L^s(\mu)$ contains $\ell^s_N$ isometrically for every $N$, spanned by normalized indicators of disjoint sets. For the unit vectors of $\ell^s_N$, the power mean inequality gives $\gN{(e_k)}\ge\E(\sum_k|g_k|^s)^{1/s}\ge N^{1/s}\E|g_1|$, while $(\sum_k\|e_k\|^p)^{1/p}=N^{1/p}$. So the type $p$ constants of $L^s(\mu)$ are infinite, and Proposition~\ref{typeprop} excludes it. An infinite-dimensional $L^\infty(\mu)$ contains $\ell^\infty_N$ isometrically for every $N$ and has no nontrivial type.

(iii) The positive part is the main theorem of \cite{Sch}. Conversely, the diagonal matrices in $S^a$ form a copy of $\ell^a$, so (ii) and Proposition~\ref{perm}(a) give $p\le a$.

(iv) By the main theorem of \cite{Lor}, the constants of the $D$-dimensional spaces $\ell^{4/3,q}_D$ grow like $(1+\log D)^{|3/4-1/q|}$. These spaces are uniformly isomorphic to the spans of the first $D$ unit vectors of $\ell^{4/3,q}$, so Proposition~\ref{perm}(a) excludes $q\ne4/3$. For $q=4/3$ the space is $\ell^{4/3}$, which belongs to $\Hc$ by (ii).
\end{proof}

\smallskip\noindent\textbf{Gaussian type and cotype.}
Let $\mathsf T_s$ consist of spaces satisfying the type inequality at $s$ and let $\mathsf K$ consist of K-convex spaces. At the three-dimensional endpoint we have the strict inclusions
\[
 \mathsf T_{8/5}\subsetneq\Hc\subsetneq\mathsf T_{4/3}\subsetneq\mathsf K .
\]
The first inclusion follows from \cite{SS}. More generally, attained Gaussian type $q$ implies $X\in\Hc_{d,p}$ for $1<p\le\min\{\pj,dq/(d-1+q)\}$, and this range is sharp. At the critical exponent the least such type is $2(d+1)/(d+2)$, which equals $8/5$ for $d=3$. The second follows from Proposition~\ref{typeprop}. Both inclusions are strict. The space $\ell^{4/3}$ belongs to $\Hc$ but has no type above $4/3$. In the other direction, for $2<q<\infty$ the spaces
\[
 L^{4/3,q}(0,1)\qquad\text{and}\qquad L^{4/3}\big((0,1);L^q(0,1)\big)
\]
both have attained type $4/3$ and optimal cotype $q$, but only the second belongs to $\Hc$ \cite[Corollary~7.3]{Lor}. The second also follows from Proposition~\ref{perm}(d). Thus membership in $\Hc$ is not determined by type and cotype exponents.

To see the last strict inclusion, take $\ell^{6/5}$. It has nontrivial type, hence is K-convex, but its unit vectors rule out type $4/3$ just as in Example~\ref{examples}(ii).

\smallskip\noindent\textbf{Independence from UMD.}
The same $\ell^{6/5}$ is UMD and fails \eqref{Hthree}. Theorem~12.2 of \cite{II} gives UMD spaces with identical best constants at every length for Gaussian and Rademacher type and cotype, consecutive Fourier coefficients on the circle and martingale transforms at two. Some satisfy \eqref{Hthree} and others fail it. Conversely, James constructed nonreflexive spaces of type $2$ \cite{James}. If necessary one may complexify them. Type $2$ persists by splitting the vectors into real and imaginary parts and using \eqref{randcomp} for real and circular Gaussians. The real space remains a closed real subspace, so nonreflexivity persists. These spaces satisfy (H) by \cite{SS} and fail UMD by reflexivity of UMD spaces \cite{HNVW1}.

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.17\linewidth}Y@{}}
\toprule
Space & In $\Hc$? & Source\\
\midrule
Hilbert spaces; finite-dimensional spaces & yes & Example~\ref{examples}(i)\\
$L^s(\mu)$ infinite-dimensional, $1\le s\le\infty$ & iff $4/3\le s<\infty$ & Example~\ref{examples}(ii)\\
Schatten classes $S^a$, $1<a<\infty$ & iff $a\ge4/3$ & \cite{Sch}; Example~\ref{examples}(iii)\\
Lorentz spaces $\ell^{4/3,q}$, $1\le q<\infty$ & iff $q=4/3$ & \cite{Lor}; Example~\ref{examples}(iv)\\
$L^{4/3}((0,1);L^q(0,1))$, $2<q<\infty$ & yes & Proposition~\ref{perm}(d)\\
$L^{4/3,q}(0,1)$, $2<q<\infty$ & no & \cite{Lor}; same type and cotype as the row above\\
spaces of attained type $8/5$ & yes & \cite{SS}\\
James's nonreflexive spaces of type 2 & yes & \cite{James,SS}; not UMD\\
UMD spaces $Y_A$ in \cite[Theorem~12.2]{II} & iff $A$ is finite & same type and cotype constants\\
\bottomrule
\end{tabularx}
\caption{Membership in the Hermite class $\Hc=\Hc_{3,4/3}$ for the spaces discussed in Section~\ref{geometry:examples}.}
\label{tab:examples}
\end{table}

\FloatBarrier
\Needspace{12\baselineskip}
\lead{A Gaussian field on the integer lattice}\label{latticesec}
We prove the equivalence of \eqref{Hthree} and \eqref{gridtest} in a form that also recovers each local norm. For a standard real Gaussian vector $G$ in $\R^d$, put
\[
 K_d(t)=\E\cos(\pi tG_1/|G|),\qquad
 \E Z_k\overline{Z_l}=K_d(|k-l|),\qquad \E Z_kZ_l=0\quad(k,l\in\Z^d).
\]
These formulas specify a centred circular Gaussian field. Indeed $G/|G|$ is uniform on the sphere, so rotation invariance and symmetry give
\[
 K_d(|k-l|)=\int_{\sD} e_k\overline{e_l}\dd\sigma,
 \qquad e_k(\omega)=e^{-i\pi k\cdot\omega}.
\]
Thus every finite covariance matrix is a Gram matrix. For $d=3$ the first coordinate is uniform on $[-1,1]$, giving $K_3(t)=\sin(\pi t)/(\pi t)$ with $K_3(0)=1$.

Let $L_R$ be the least constant in
\[
 \Big(\E\Big\|\sum_{|k|\le R} Z_kx_k\Big\|^2\Big)^{1/2}
 \le L_R\Big(\sum_{|k|\le R}\|x_k\|^p\Big)^{1/p}.
\]
The left side equals $\G_\sigma(\sum_{|k|\le R}e_kx_k)$ by Section~\ref{sec:gauss}.

\begin{proposition}\label{lattice}
For $d\ge2$, $1<p\le2$ and $R\ge1$,
\[
 S_R\le \pi^{d/p'} L_R
 \le (1-\pi^2/24)^{-1} S_{\pi(R+\sqrt d/2)} .
\]
Consequently $L_{\sqrt n}\asymp_{d,p}\Hp_{d,p,n}(X)$, and $X$ satisfies \eqref{Htest} if and only if $\sup_{R\ge1}L_R<\infty$.
\end{proposition}
\begin{proof}
Let $Q=[-\pi/2,\pi/2)^d$. Partition the Fourier integral for a smooth tensor supported in $B(0,R)$ into the cubes $\pi k+Q$. For $u\in Q$ we have $|\pi k_j+u_j|\ge\pi|k_j|/2$ in each coordinate. Thus only $|k|\le R$ can contribute, and
\[
 \widehat f(\omega)=\int_Q e^{-iu\cdot\omega}\sum_{|k|\le R}e_k(\omega)f(\pi k+u)\dd u .
\]
Multiplication by the phase preserves the Gaussian norm by (G2). The triangle inequality, the definition of $L_R$ and H\"older's inequality give
\[
 \G_\sigma(\widehat f)\le L_R\int_Q\Big(\sum_k\|f(\pi k+u)\|^p\Big)^{1/p}\dd u
 \le L_R|Q|^{1/p'}\|f\|_p .
\]

Conversely take $f=\sum_{|k|\le R}\one_{\pi k+Q}x_k$, supported up to null sets in the ball of radius $\pi(R+\sqrt d/2)$. For $U$ uniform on $Q$,
\[
 \widehat f(\omega)=|Q|\,b(\omega)\sum_{|k|\le R}e_k(\omega)x_k,\qquad
 b(\omega)=\E\cos(U\cdot\omega)\ge1-\tfrac12\E(U\cdot\omega)^2=1-\pi^2/24 .
\]
The last equality uses independence and variance $\pi^2/12$ in each coordinate. Apply (G2) to multiplication by $1/b$ and use $\|f\|_p=|Q|^{1/p}(\sum_k\|x_k\|^p)^{1/p}$. This proves the other bound. The covering estimate \eqref{cover} and Theorem~\ref{local} give the conclusions.
\end{proof}

\mysec{From Gaussian polynomials to spherical averages}{polarproof}
\noindent\textbf{How one degree selects a spatial scale.}
For the Gaussian density $\phi$, the Fourier transform of $h_\alpha\phi$ equals $(-i)^{|\alpha|}\xi^\alpha e^{-|\xi|^2/2}/\sqrt{\alpha!}$. In polar coordinates, degree $n$ therefore gives the radial weight $r^{n+d-1}e^{-r^2/2}$, concentrated within order one of $\sqrt n$ (Figure~\ref{fig:shell}). After rescaling, the sphere has radius one and the corresponding spatial scale is $\sqrt n$.
\begin{figure}[!htb]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.8\linewidth,height=4.9cm,
 xmin=0.4,xmax=1.6,ymin=0,ymax=1.1,
 xlabel={$r/\sqrt n$},ylabel={relative weight},
 xtick={0.5,0.75,1,1.25,1.5},ytick={0,0.5,1},
 axis lines=left,tick label style={font=\small},label style={font=\small},
 legend style={draw=none,font=\small,at={(0.99,0.97)},anchor=north east},
 samples=400,domain=0.4:1.6]
\addplot[thick,linkblue!65,dotted] {exp(12*ln(x*sqrt(10)/sqrt(12)) - 10*x^2/2 + 12/2)};
\addlegendentry{$n=10$}
\addplot[thick,accent,dashed] {exp(102*ln(x*sqrt(100)/sqrt(102)) - 100*x^2/2 + 102/2)};
\addlegendentry{$n=100$}
\addplot[thick,linkblue] {exp(1002*ln(x*sqrt(1000)/sqrt(1002)) - 1000*x^2/2 + 1002/2)};
\addlegendentry{$n=1000$}
\end{axis}
\end{tikzpicture}
\caption{Radial weights in dimension three, normalized to have maximum one. Their width stays of order one in $r$ and shrinks like $n^{-1/2}$ in $r/\sqrt n$.}
\label{fig:shell}
\end{figure}

This section contains the two identities behind Theorem~\ref{local}. The first, \eqref{iso}, rewrites the dilated Hermite coefficients of $F(G)$ as the pairings of a Gaussian-weighted function $f$ on $\R^d$ with the functions $h_\alpha\phi$. The second, \eqref{polar}, writes these pairings as an average of $\widehat f$ over spheres of radius $r$, weighted by the radial law $\rho_n$ of Figure~\ref{fig:shell}, followed by a fixed operator $T_n$ on the unit sphere. Section~\ref{locproof} compares this average with restriction to a single sphere.

\lead{A single operator for every input exponent}
Put $a=\sqrt{p'}$ and, for $f\in L^p(\R^d;X)$,
\[
 A_nf=\left(\int h_\alpha(y)\phi(y)f(y)\dd y\right)_{|\alpha|=n}.
\]
The integrals converge because $h_\alpha\phi\in L^{p'}$. We measure the list $A_nf$ in the Gaussian norm $\gN{\cdot}$ and write $\|A_n\|$ for the norm of $A_n$ from $L^p(\R^d;X)$ to lists with this norm.

The next lemma removes the Gaussian weight from the input, so that one operator $A_n$ serves every exponent $p$.
\begin{lemma}\label{lem:iso}
For $F(G)\in L^p(\Omega;X)$ put $f(y)=a^de^{-(a^2-1)|y|^2/2}F(ay)$. Then
\begin{equation}\label{iso}
 c(F)=A_nf,\qquad \|f\|_{L^p(dy;X)}=D_{d,p}\|F(G)\|_p,\qquad
 D_{d,p}=a^{d/p'}(2\pi)^{d/(2p)}.
\end{equation}
Every $f\in L^p(\R^d;X)$ arises in this way. Consequently $\M_{d,p,n}(X)=D_{d,p}\|A_n\|$.
\end{lemma}
\begin{proof}
Substituting $G=ay$,
\[
 c_\alpha(F)=\int h_\alpha(z/a)F(z)\phi(z)\dd z=\int h_\alpha(y)\,a^d\phi(ay)F(ay)\dd y ,
\]
and $a^d\phi(ay)=\phi(y)\,a^de^{-(a^2-1)|y|^2/2}$. This is the first identity. For the second, note that $p(a^2-1)=p/(p-1)=a^2$, so
\[
 \|f\|_p^p=a^{dp}\int e^{-a^2|y|^2/2}\|F(ay)\|^p\dd y=a^{d(p-1)}(2\pi)^{d/2}\E\|F(G)\|^p .
\]
Given $f$, the function $F(z)=a^{-d}e^{(a^2-1)|z|^2/(2a^2)}f(z/a)$ satisfies the hypothesis and produces $f$. Taking suprema gives the last statement.
\end{proof}
Equivalently, the degree-$n$ Taylor term of $\phi*f$ at zero is
\[
 \sum_{|\alpha|=n}(A_nf)_\alpha\frac{z^\alpha}{\sqrt{\alpha!}}.
\]
Indeed $\partial^\alpha(\phi*f)(0)=\int(\partial^\alpha\phi)(-y)f(y)\dd y=\sqrt{\alpha!}(A_nf)_\alpha$ by parity. This gives a second application of the same constants, to high derivatives of Gaussian smoothing. Translation gives the same bound at every centre.

\lead{Angular integration}
Let $m_n=\int|\omega_1|^n\dd\sigma(\omega)$ and define, for $z\in\C^d$ and $u\in L^2(\sigma)$,
\[
 \Psi_n(z)_\alpha=\sqrt{n!/\alpha!}\, z^\alpha\quad(|\alpha|=n),\qquad
 T_n u=m_n^{-1/2}\int\Psi_n(\omega)u(\omega)\dd\sigma(\omega).
\]
Put $P_n u(\omega)=(u(\omega)+(-1)^n u(-\omega))/2$, the orthogonal projection onto functions with the parity of $n$. For $\omega\in\sD$ let $k_\omega$ be the measure $2m_n^{-1}(\omega\cdot\nu)^n\one_{\{\omega\cdot\nu>0\}}\dd\sigma(\nu)$ on the hemisphere centred at $\omega$.

\Needspace{9\baselineskip}
The next lemma collects the properties of $T_n$ that we need. It is a contraction that sees only the parity of $n$, and $T_n^*T_n$ averages over a cap of angular size about $n^{-1/2}$.
\begin{lemma}\label{lem:angular}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\ip{\Psi_n(z)}{\Psi_n(w)}=\ip zw^n$ for $z,w\in\C^d$, where $\ip zw=\sum_iz_i\overline{w_i}$.
\item $T_n^*T_nu(\omega)=m_n^{-1}\int(\omega\cdot\nu)^nu(\nu)\dd\sigma(\nu)=\int P_nu\dd k_\omega$, and $k_\omega$ is a probability measure.
\item $\|T_n\|\le1$ and $T_n=T_nP_n$.
\item $m_n=\dfrac{\Gamma(d/2)\Gamma((n+1)/2)}{\sqrt\pi\,\Gamma((n+d)/2)}\asymp_dn^{-(d-1)/2}$ and $m_{n+2}/m_n=(n+1)/(n+d)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This is the multinomial theorem: $\sum_{|\alpha|=n}\frac{n!}{\alpha!}z^\alpha\overline w^\alpha=(\sum_iz_i\overline{w_i})^n$. (b) Since $\Psi_n(\omega)$ is real, the adjoint is $T_n^*c(\omega)=m_n^{-1/2}\sum_\alpha c_\alpha\Psi_n(\omega)_\alpha$, and (a) gives the first formula. Split the integral according to the sign of $\omega\cdot\nu$ and substitute $\nu\mapsto-\nu$ where it is negative. This gives $m_n^{-1}\int_{\omega\cdot\nu>0}(\omega\cdot\nu)^n\,2P_nu(\nu)\dd\sigma(\nu)$. By rotation invariance $\int|\omega\cdot\nu|^n\dd\sigma(\nu)=m_n$, so $k_\omega$ has mass one. (c) By (b), the absolute value of the kernel of $T_n^*T_n$ has integral one in each variable. Schur's test gives $\|T_n^*T_n\|\le1$. Since $\Psi_n(-\omega)=(-1)^n\Psi_n(\omega)$, the substitution $\omega\mapsto-\omega$ gives $T_nu=T_nP_nu$. (d) Under $\sigma$, the square $\omega_1^2$ has the beta law with parameters $1/2$ and $(d-1)/2$. Hence $m_n$ is a ratio of beta functions, which is the displayed formula. The ratio $m_{n+2}/m_n$ follows from $\Gamma(x+1)=x\Gamma(x)$, and the asymptotics from Stirling's formula.
\end{proof}

\lead{Radial integration}
Write $J_n=\int_0^\infty r^{n+d-1}e^{-r^2/2}\dd r=2^{(n+d)/2-1}\Gamma((n+d)/2)$ and $\dd\rho_n=J_n^{-1}r^{n+d-1}e^{-r^2/2}\dd r$. Let $|\sD|$ denote the surface area of the unit sphere.

The next identity is the heart of the paper. It says that the degree-$n$ coefficients of a function are an average of its Fourier transform over spheres, with radial law $\rho_n$, followed by $T_n$.
\begin{lemma}\label{lem:polar}
For every $f\in L^1(\R^d;X)$, in particular for every $f\in L^p(\R^d;X)$ with compact support,
\begin{equation}\label{polar}
 A_nf=i^n b_n T_n\left(\int_0^\infty\widehat f(r\,\cdot)\dd\rho_n(r)\right),\qquad
 b_n=\frac{|\sD|}{(2\pi)^d}\frac{\sqrt{m_n}J_n}{\sqrt{n!}} .
\end{equation}
Moreover
\begin{equation}\label{bn}
 b_n^2=\frac{1}{(2\pi)^d\,\Gamma(d/2)}\,\frac{\Gamma((n+d)/2)}{\Gamma((n+2)/2)},\qquad b_n\asymp_dn^{(d-2)/4}.
\end{equation}
\end{lemma}
\begin{proof}
For $w\in\C^d$, integration by parts and $\int\phi(y)e^{w\cdot y}\dd y=e^{w\cdot w/2}$ give
\begin{equation}\label{HG}
 \int h_\alpha(y)\phi(y)e^{w\cdot y}\dd y=\frac{1}{\sqrt{\alpha!}}\int\phi(y)\,\partial^\alpha e^{w\cdot y}\dd y=\frac{w^\alpha e^{w\cdot w/2}}{\sqrt{\alpha!}},\qquad w\cdot w=\sum_iw_i^2 .
\end{equation}
Let $k=h_\alpha\phi$, a Schwartz function. For scalar $f\in L^1$, Fourier inversion for $k$ and Fubini's theorem give $\int fk\dd y=(2\pi)^{-d}\int\widehat f(\xi)\widehat k(-\xi)\dd\xi$. By \eqref{HG} with $w=i\xi$, $\widehat k(-\xi)=(i\xi)^\alpha e^{-|\xi|^2/2}/\sqrt{\alpha!}$. Write $\xi=r\omega$, so that $\dd\xi=|\sD|r^{d-1}\dd r\dd\sigma(\omega)$. Since $(ir\omega)^\alpha/\sqrt{\alpha!}=i^nr^n\Psi_n(\omega)_\alpha/\sqrt{n!}$,
\[
 (A_nf)_\alpha=\frac{i^n|\sD|}{(2\pi)^d\sqrt{n!}}\int_0^\infty r^{n+d-1}e^{-r^2/2}\int_{\sD}\Psi_n(\omega)_\alpha\,\widehat f(r\omega)\dd\sigma(\omega)\dd r,
\]
which is \eqref{polar} for scalar $f$. For tensors apply it to each component. For general $f$, approximate in $L^1(\R^d;X)$ by finite tensors. On the left $h_\alpha\phi$ is bounded. On the right the Fourier transforms converge uniformly, $\rho_n$ is a probability measure and each component of $T_n$ integrates against a bounded kernel. Thus both sides converge in every coordinate.

For \eqref{bn}, insert the formula for $m_n$ into $b_n^2$, and use the duplication formula $n!=2^n\pi^{-1/2}\Gamma((n+1)/2)\Gamma((n+2)/2)$ together with $|\sD|=2\pi^{d/2}/\Gamma(d/2)$. The asymptotics follow from $\Gamma(x+c)/\Gamma(x)\sim x^c$.
\end{proof}

\Needspace{12\baselineskip}
The last lemma of this section records what we need about the radial law $\rho_n$. It is concentrated at distance $O(1)$ from $\sqrt n$, as Figure~\ref{fig:shell} shows.
\begin{lemma}\label{lem:radial}
Under $\rho_n$ the variable $r^2$ has the chi-square law with $n+d$ degrees of freedom. Consequently:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\rho_n(r^2\le n/4+d)\le(e/2)^{d/2}e^{-n/5}$;
\item $\int|r-\sqrt n|\dd\rho_n(r)\le d+\sqrt{2(d+1)}$;
\item $\int r^{-d/p'}\dd\rho_n(r)=2^{-d/(2p')}\dfrac{\Gamma((n+d-d/p')/2)}{\Gamma((n+d)/2)}=n^{-d/(2p')}(1+o(1))$ as $n\to\infty$.
\end{enumerate}
\end{lemma}
\begin{proof}
The density of $\rho_n$ is that of the length of a standard Gaussian vector in $\R^{n+d}$. (a) For the chi-square law with $k$ degrees of freedom, $\E e^{-r^2/2}=2^{-k/2}$. Markov's inequality applied to $e^{-r^2/2}$ gives $\rho_n(r^2\le s)\le e^{s/2}2^{-(n+d)/2}$. With $s=n/4+d$ this equals $(e/2)^{d/2}(e^{1/4}/2)^{n/2}$, and $\tfrac12\log(e^{1/4}/2)<-1/5$. (b) We have $|r-\sqrt n|\le|r^2-n|/\sqrt n$ and $\E|r^2-n|\le d+(\mathrm{Var}\,r^2)^{1/2}=d+\sqrt{2(n+d)}$. Divide by $\sqrt n\ge1$. (c) Use $\int_0^\infty r^{s-1}e^{-r^2/2}\dd r=2^{s/2-1}\Gamma(s/2)$ for $s=n+d-d/p'$ and $s=n+d$, and $\Gamma(x-c)/\Gamma(x)\sim x^{-c}$.
\end{proof}

\mysec{Proof of the local comparison}{locproof}
By Lemma~\ref{lem:iso}, $\Hp_{d,p,n}(X)=n^{d/(2p')-(d-2)/4}D_{d,p}\|A_n\|$, and $b_n\asymp_dn^{(d-2)/4}$ by \eqref{bn}. Theorem~\ref{local} is therefore equivalent to
\begin{equation}\label{goal}
 \|A_n\|\asymp_{d,p}b_n n^{-d/(2p')}S_{\sqrt n}.
\end{equation}
Formula \eqref{polar} alone would give an upper bound in terms of $S_\infty$. To keep the radius local we sum distant pieces of the input with a uniform gain.

\idea The upper bound splits the input into unit cubes. An exponential weight attached to each cube makes the contributions of distant cubes summable (Section~\ref{ss:cube}). For the lower bound we rescale an input supported in a ball of radius $R$ by the factor $1/\sqrt n$ and compare the resulting coefficients with true restriction. Two errors appear. The radius $r$ in \eqref{polar} is close to $\sqrt n$ but not equal to it (Section~\ref{ss:radial}). The operator $T_n^*T_n$ is close to, but not equal to, the identity on functions with the parity of $n$ (Section~\ref{ss:angular}). Both errors are of relative size $R/\sqrt n$, and they are absorbed by taking $R$ a small multiple of $\sqrt n$. A last step recovers the functions of the other parity (Section~\ref{ss:parity}).

\lead{An exponential weight on a unit cube}\label{ss:cube}
For $t\in\R^d$ and $r>0$ put $u=\sqrt{r^2+|t|^2}$ and $z_\omega=(t+ir\omega)/u$ for $\omega\in\sD$. Since $t$ and $\omega$ are real, $z_\omega$ is a unit vector of $\C^d$. Define
\[
 V_rv=\int\Psi_n(z_\omega)v(\omega)\dd\sigma(\omega),\qquad v\in L^2(\sigma).
\]
For $t=0$ this is $i^n\sqrt{m_n}\,T_n$. The next lemma shows that for large $r$ the small factor $\sqrt{m_n}$ survives a shift by a bounded vector $t$.
\begin{lemma}\label{lem:gram}
Always $\|V_r\|\le1$. If $|t|\le\sqrt d$ and $r\ge\sqrt n/2$, then $\|V_r\|\le C_d\sqrt{m_n}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:angular}(a),
\[
 \|V_rv\|^2=\iint\ip{z_\omega}{z_\nu}^n v(\omega)\overline{v(\nu)}\dd\sigma(\omega)\dd\sigma(\nu),
\]
so $V_r^*V_r$ is an integral operator whose kernel has absolute value $|\ip{z_\omega}{z_\nu}|^n\le1$. Schur's test gives the first claim. For the second we use Lagrange's identity
\[
 |z|^2|w|^2-|\ip zw|^2=\tfrac12\sum_{i,j}|z_iw_j-z_jw_i|^2,\qquad z,w\in\C^d .
\]
For $z=z_\omega$ and $w=z_\nu$, the real part of $z_iw_j-z_jw_i$ is $-(r/u)^2(\omega_i\nu_j-\omega_j\nu_i)$, and $\frac12\sum_{i,j}(\omega_i\nu_j-\omega_j\nu_i)^2=1-(\omega\cdot\nu)^2$. Hence
\[
 1-|\ip{z_\omega}{z_\nu}|^2\ge(r/u)^4\big(1-(\omega\cdot\nu)^2\big).
\]
If $r\ge\sqrt n/2$ and $|t|^2\le d$, then $(r/u)^2\ge(n/4)/(n/4+d)\ge1/(1+4d)$. With $\kappa=(1+4d)^{-2}$ and $1-x\le e^{-x}$ we get $|\ip{z_\omega}{z_\nu}|^n\le e^{-\kappa n(1-(\omega\cdot\nu)^2)/2}$. For fixed $\omega$, the inner product $\omega\cdot\nu$ has density $c_d(1-s^2)^{(d-3)/2}$ on $(-1,1)$ under $\sigma$. Substituting $s=\cos\theta$ and using $2\theta/\pi\le\sin\theta\le\theta$ on $[0,\pi/2]$,
\begin{align*}
 \int e^{-\kappa n(1-(\omega\cdot\nu)^2)/2}\dd\sigma(\nu)
 &=2c_d\int_0^{\pi/2}e^{-\kappa n\sin^2\theta/2}\sin^{d-2}\theta\dd\theta\\
 &\le2c_d\int_0^\infty e^{-2\kappa n\theta^2/\pi^2}\theta^{d-2}\dd\theta\lesssim_dn^{-(d-1)/2}.
\end{align*}
Schur's test and Lemma~\ref{lem:angular}(d) give $\|V_r\|^2\lesssim_dm_n$.
\end{proof}

The next lemma is the local estimate for one unit cube. The weight $e^{t\cdot y}$ will absorb the decay of the Gaussian factor away from the origin.
\begin{lemma}\label{lem:cube}
Let $h\in L^p(\R^d;X)$ be a finite tensor vanishing outside a cube of side one, in any position, and let $t\in\R^d$ with $|t|\le\sqrt d$. Then
\begin{equation}\label{expshift}
 \gN{A_n(e^{t\cdot y}h)}\lesssim_{d,p} b_n n^{-d/(2p')}S_{\sqrt n}\|h\|_p .
\end{equation}
\end{lemma}
\begin{proof}
\pstep{Step 1. The integral formula} The function $h_\alpha\phi\,e^{t\cdot y}$ is a Schwartz function. As in the proof of Lemma~\ref{lem:polar}, \eqref{HG} with $w=t+i\xi$ gives
\[
 \big(A_n(e^{t\cdot y}h)\big)_\alpha=(2\pi)^{-d}\int\widehat h(\xi)\,\frac{(t+i\xi)^\alpha}{\sqrt{\alpha!}}\,e^{(|t|^2-|\xi|^2)/2+it\cdot\xi}\dd\xi .
\]
In polar coordinates $\xi=r\omega$ we have $(t+ir\omega)^\alpha=u^nz_\omega^\alpha$, and $z^\alpha/\sqrt{\alpha!}=\Psi_n(z)_\alpha/\sqrt{n!}$. Hence
\[
 A_n(e^{t\cdot y}h)=\frac{e^{|t|^2/2}|\sD|}{(2\pi)^d\sqrt{n!}}\int_0^\infty u^nr^{d-1}e^{-r^2/2}\,V_r(v_r)\dd r,\qquad v_r(\omega)=e^{irt\cdot\omega}\widehat h(r\omega).
\]
By (G4), (G2) and $|e^{irt\cdot\omega}|=1$,
\begin{equation}\label{cubeint}
 \gN{A_n(e^{t\cdot y}h)}\le\frac{e^{|t|^2/2}|\sD|}{(2\pi)^d\sqrt{n!}}\int_0^\infty u^nr^{d-1}e^{-r^2/2}\,\|V_r\|\,\G_\sigma(\widehat h(r\,\cdot))\dd r .
\end{equation}
We also need a bound for the radial weight. Substitute $r\dd r=u\dd u$ and use $r^{d-2}\le u^{d-2}$ and $e^{-r^2/2}=e^{|t|^2/2}e^{-u^2/2}$. This gives, for $0<r_0\le\infty$,
\begin{equation}\label{subst}
 \int_0^{r_0}u^nr^{d-1}e^{-r^2/2}\dd r\le e^{|t|^2/2}J_n\,\rho_n\big(r^2\le r_0^2+|t|^2\big).
\end{equation}

\pstep{Step 2. Large radii} Let $L=\sqrt n$ and $r\ge L/2$. In estimating $\G_\sigma(\widehat h(r\,\cdot))$ alone, we may centre the cube at the origin, since translation multiplies $\widehat h$ by a unimodular function. It is then contained in $B(0,\sqrt d)$. By \eqref{dil}, (R1) and \eqref{cover},
\[
 \G_\sigma(\widehat h(r\,\cdot))\le r^{-d/p'}S_{r\sqrt d}\|h\|_p\le C_d\,r^{-d/p'}\big(1+r\sqrt d/L\big)^{d/p'}S_L\|h\|_p\le C_{d,p}L^{-d/p'}S_L\|h\|_p,
\]
since $r^{-1}+\sqrt d/L\le(2+\sqrt d)/L$. Insert this and Lemma~\ref{lem:gram} into \eqref{cubeint}, and use \eqref{subst} with $r_0=\infty$. The part of \eqref{cubeint} with $r\ge L/2$ is at most
\[
 C_{d,p}\,e^{|t|^2}\frac{|\sD|\sqrt{m_n}J_n}{(2\pi)^d\sqrt{n!}}L^{-d/p'}S_L\|h\|_p=C_{d,p}\,e^{|t|^2}b_n n^{-d/(2p')}S_{\sqrt n}\|h\|_p .
\]

\pstep{Step 3. Small radii} For $r<L/2$ use $\|V_r\|\le1$ and $\G_\sigma(\widehat h(r\,\cdot))\le\|h\|_1\le\|h\|_p$. This follows from \eqref{trivial} applied to a dilate of $h$, and Hölder's inequality on a set of measure one. By \eqref{subst} with $r_0=L/2$ and Lemma~\ref{lem:radial}(a), the part of \eqref{cubeint} with $r<L/2$ is at most
\[
 e^{|t|^2}(e/2)^{d/2}e^{-n/5}\frac{|\sD|J_n}{(2\pi)^d\sqrt{n!}}\|h\|_p=e^{|t|^2}(e/2)^{d/2}e^{-n/5}m_n^{-1/2}b_n\|h\|_p .
\]
By Lemma~\ref{lem:angular}(d) and \eqref{cover}, $e^{-n/5}m_n^{-1/2}\lesssim_{d,p}n^{-d/(2p')}\lesssim_dn^{-d/(2p')}S_{\sqrt n}$. Since $|t|^2\le d$, Steps 2 and 3 prove \eqref{expshift}.
\end{proof}

\lead{The upper bound}
Let $f\in L^p(\R^d;X)$ be a finite tensor with compact support. For $j\in\Z^d$ let $Q_j=j+[-1/2,1/2)^d$, let $t(j)\in\{-1,0,1\}^d$ have coordinates $\operatorname{sgn}j_i$, and put $h_j=e^{-t(j)\cdot y}f\one_{Q_j}$. Then $f=\sum_je^{t(j)\cdot y}h_j$, a finite sum. On $Q_j$ we have $\operatorname{sgn}(j_i)\,y_i\ge|j_i|-1/2$ for every coordinate with $j_i\ne0$. Hence $t(j)\cdot y\ge|j|_1-d/2$, and $\|h_j\|_p\le e^{d/2-|j|_1}\|f\|_p$. Lemma~\ref{lem:cube} and the triangle inequality give
\[
 \gN{A_nf}\le C_{d,p}\,b_n n^{-d/(2p')}S_{\sqrt n}\,e^{d/2}\sum_{j\in\Z^d}e^{-|j|_1}\,\|f\|_p,
\]
and $\sum_je^{-|j|_1}=\coth(1/2)^d$. By density, this proves the upper half of \eqref{goal}.

\lead{The reverse inequality}
Put $L=\sqrt n$. Let $f$ be a smooth finite tensor vanishing outside $B(0,R)$ with $1\le R\le L$, and set $f_n(y)=L^{d/p}f(Ly)$. Then $\|f_n\|_p=\|f\|_p$ and $\widehat{f_n}(\xi)=L^{-d/p'}\widehat f(\xi/L)$, so \eqref{polar} gives
\begin{equation}\label{scaled}
 A_n f_n=i^n b_n L^{-d/p'} T_n u_n,\qquad
 u_n=\int\widehat f((r/L)\,\cdot)\dd\rho_n(r).
\end{equation}
Write $h=\widehat f|_{\sD}$. We shall prove
\begin{equation}\label{error}
 \G_\sigma(P_nh)\le \gN{T_nu_n}+C_{d,p}(R/L)S_R\|f\|_p .
\end{equation}
Two errors have to be estimated. First, $u_n$ averages $\widehat f$ over spheres of radius close to one instead of restricting it to the unit sphere. Second, $T_n^*T_n$ is only approximately the identity on functions with the parity of $n$.

\lead{Radial error}\label{ss:radial}
The first lemma compares the radial average $u_n$ with the restriction $h$.
\begin{lemma}\label{lem:radialerr}
With the notation above, $\G_\sigma(u_n-h)\le C_{d,p}(R/L)S_R\|f\|_p$.
\end{lemma}
\begin{proof}
By (G4), $\G_\sigma(u_n-h)\le\int\G_\sigma(\widehat f(s\,\cdot)-\widehat f)\dd\rho_n(r)$ with $s=r/L$. Let first $s\ge1/2$. The derivative of $\tau\mapsto\widehat f(\tau\omega)$ is $-i\sum_j\omega_j\widehat{y_jf}(\tau\omega)$, so
\[
 \widehat f(s\,\cdot)-\widehat f=-i\int_1^s\sum_{j=1}^d\omega_j\,\widehat{y_jf}(\tau\,\cdot)\dd\tau .
\]
Each $y_jf$ vanishes outside $B(0,R)$, and $\|y_jf\|_p\le R\|f\|_p$. For $\tau$ between $1$ and $s$, \eqref{dil} gives $\G_\sigma(\widehat{y_jf}(\tau\,\cdot))\le\tau^{-d/p'}S_{\tau R}R\|f\|_p\le C_{d,p}RS_R\|f\|_p$. For $\tau\le1$ we used $\tau\ge1/2$ and monotonicity, and for $\tau\ge1$ we used \eqref{cover} with $b=\tau$. Multiplication by $\omega_j$ costs nothing by (G2), so (G4) yields
\[
 \G_\sigma(\widehat f(s\,\cdot)-\widehat f)\le C_{d,p}RS_R\|f\|_p\,|s-1|\qquad(s\ge1/2).
\]
For $s<1/2$ use \eqref{trivial} for $f$ and its dilate: $\G_\sigma(\widehat f(s\,\cdot)-\widehat f)\le2\|f\|_1\le C_dR^{d/p'}\|f\|_p$. By Lemma~\ref{lem:radial}(a),(b) and $R\le L$,
\begin{align*}
 \G_\sigma(u_n-h)&\le C_{d,p}RS_R\|f\|_p\,\frac1L\int|r-L|\dd\rho_n(r)+C_dR^{d/p'}\|f\|_p\,\rho_n(r<L/2)\\
 &\le C_{d,p}\Big(\frac RLS_R+L^{d/p'}e^{-L^2/5}\Big)\|f\|_p .
\end{align*}
Finally $L^{d/p'}e^{-L^2/5}\lesssim_{d,p}L^{-1}\le R/L$, and $S_R\ge c_d$ by \eqref{cover}.
\end{proof}

\lead{Angular error}\label{ss:angular}
The second lemma measures how far $T_n^*T_n$ is from the identity on functions with the parity of $n$. Let $\nabla_{\sD}$ denote the tangential gradient.
\begin{lemma}\label{lem:angerr}
For every smooth scalar function $v$ on $\sD$,
\[
 \|(P_n-T_n^*T_n)v\|_{L^2(\sigma)}^2\le\frac{\pi^2}{4}\,\frac{d-1}{n+d}\,\|\nabla_{\sD} v\|_{L^2(\sigma)}^2 .
\]
Consequently $\G_\sigma((P_n-T_n^*T_n)h)\le C_d(R/L)S_R\|f\|_p$.
\end{lemma}
\begin{proof}
Put $w=P_nv$. By Lemma~\ref{lem:angular}(b) and Jensen's inequality,
\[
 |(P_n-T_n^*T_n)v(\omega)|^2=\Big|\int\big(w(\omega)-w(\nu)\big)\dd k_\omega(\nu)\Big|^2\le\int|w(\omega)-w(\nu)|^2\dd k_\omega(\nu).
\]
Write $\nu=\cos\vartheta\,\omega+\sin\vartheta\,e$ with $\vartheta\in[0,\pi/2)$ and $e$ a unit vector orthogonal to $\omega$. The density of $k_\omega$ depends only on $\omega\cdot\nu$. So under $k_\omega$ the angle $\vartheta$ has a law $\lambda_n$ that does not depend on $\omega$, and $e$ is independent of $\vartheta$ and uniform on the unit sphere of $\omega^\perp$. The great circle $\gamma(s)=\cos s\,\omega+\sin s\,e$ has unit speed, so the Cauchy--Schwarz inequality gives $|w(\omega)-w(\nu)|^2\le\vartheta\int_0^\vartheta|\nabla_{\sD}w(\gamma(s))|^2\dd s$. Now let $\omega$ be uniform on $\sD$. The joint law of $(\omega,e)$ is invariant under all rotations, so for each fixed $s$ the point $\gamma(s)$ is uniform on $\sD$. Integrating over $\omega$ we obtain
\[
 \|(P_n-T_n^*T_n)v\|_2^2\le\int\vartheta\int_0^\vartheta\|\nabla_{\sD}w\|_2^2\dd s\dd\lambda_n(\vartheta)=\|\nabla_{\sD}w\|_2^2\int\vartheta^2\dd\lambda_n(\vartheta).
\]
On $[0,\pi/2]$ we have $\vartheta^2\le(\pi^2/4)\sin^2\vartheta$, and $\int\cos^2\vartheta\dd\lambda_n=\int(\omega\cdot\nu)^2\dd k_\omega(\nu)=m_{n+2}/m_n$. Lemma~\ref{lem:angular}(d) gives $\int\vartheta^2\dd\lambda_n\le(\pi^2/4)(d-1)/(n+d)$. Finally $\|\nabla_{\sD}w\|_2\le\|\nabla_{\sD}v\|_2$, because the reflection $v\mapsto v(-\,\cdot)$ preserves gradient norms.

For the consequence, write $f=\sum_jf_jx_j$ and apply the scalar estimate to $v=\sum_jc_j\widehat{f_j}$. By (G2),
\[
 \G_\sigma((P_n-T_n^*T_n)h)\le\frac\pi2\sqrt{\frac{d-1}{n+d}}\;\G^{(d)}_\sigma(\nabla_{\sD}h),
\]
where $\G^{(d)}_\sigma$ is the Gaussian norm over $L^2(\sigma;\C^d)$, the direct sum of $d$ copies of $L^2(\sigma)$. The tangential gradient is the pointwise orthogonal projection of the ambient gradient, a contraction, and $\partial_j\widehat f=-i\widehat{y_jf}$. Hence $\G^{(d)}_\sigma(\nabla_{\sD}h)\le\sum_j\G_\sigma(\widehat{y_jf})\le dRS_R\|f\|_p$. Use $n+d\ge L^2$.
\end{proof}

\pstep{Proof of \eqref{error}} Write $P_nh=T_n^*T_nu_n+T_n^*T_n(h-u_n)+(P_n-T_n^*T_n)h$. By Lemma~\ref{lem:angular}(c) and (G2), the first two terms have Gaussian norms at most $\gN{T_nu_n}$ and $\G_\sigma(h-u_n)$. Lemmas~\ref{lem:radialerr} and~\ref{lem:angerr} bound the remaining errors.

\lead{Recovering the other parity}\label{ss:parity}
Estimate \eqref{error} controls only the part of $h$ with the parity of $n$. The other part is recovered from translates of $f$. Write $P=P_n$ and $Q=I-P$. For a scalar function $v$ on $\sD$ and $j=1,\dots,d$, the definition of $P$ gives
\[
 P(e^{i\omega_j}v)=\cos(\omega_j)\,Pv+i\sin(\omega_j)\,Qv ,
\]
because $\cos$ is even and $\sin$ is odd. Subtract $\cos(\omega_j)Pv$, multiply by $-i\sin\omega_j$ and sum over $j$. Since $\sin(t)/t$ decreases on $[0,1]$ and $|\omega_j|\le1$, the function $s(\omega)=\sum_j\sin^2\omega_j$ satisfies $s\ge\sin^2(1)\sum_j\omega_j^2=\sin^2(1)$. We obtain
\begin{equation}\label{parityid}
 Qv=\frac{-i}{s(\omega)}\sum_{j=1}^d\sin(\omega_j)\big(P(e^{i\omega_j}v)-\cos(\omega_j)Pv\big).
\end{equation}
Let $f$ be as above with $1\le R\le L/2$, and let $\tau_jf=f(\cdot+e_j)$. Then $e^{i\omega_j}h=\widehat{\tau_jf}|_{\sD}$, and $\tau_jf$ vanishes outside $B(0,2R)$. The multipliers in \eqref{parityid} are bounded by $(\sin1)^{-2}$, so (G2) and (G3) give
\[
 \G_\sigma(Qh)\le(\sin1)^{-2}\sum_{j=1}^d\big(\G_\sigma(P\widehat{\tau_jf})+\G_\sigma(Ph)\big).
\]
Put $K_n=b_n^{-1}L^{d/p'}\|A_n\|$, so that $\gN{T_nu_n}\le K_n\|f\|_p$ by \eqref{scaled}. Apply \eqref{error} with radius $2R\le L$ to $f$ and to each $\tau_jf$, and use $S_{2R}\le C_dS_R$. We obtain
\[
 \G_\sigma(h)\le\G_\sigma(Ph)+\G_\sigma(Qh)\le C_*\big(K_n+(R/L)S_R\big)\|f\|_p
\]
with a constant $C_*=C_*(d,p)\ge1$. Taking the supremum over $f$ gives $S_R\le C_*K_n+C_*(R/L)S_R$. Choose $R=L/(2C_*)$, which is admissible when $n\ge4C_*^2$. Since $S_R<\infty$ by \eqref{finiteR}, we may absorb the last term and get $S_R\le2C_*K_n$. Then \eqref{cover} gives $S_L\le C_d(2C_*)^{d/p'}S_R\lesssim_{d,p}K_n$, which is the lower half of \eqref{goal} for $n\ge4C_*^2$. For the finitely many smaller $n$, \eqref{finiteR} gives $S_{\sqrt n}\le|B(0,2C_*)|^{1/p'}$, while $\|A_n\|$ is at least the scalar norm of $A_n$, which is positive: test with scalar functions times a fixed unit vector. This completes the proof of Theorem~\ref{local}.

\mysec{Parity limits and scalar normalization}{limits}
Let $P^+$ and $P^-$ be the orthogonal projections of $L^2(\sigma)$ onto even and odd functions. Let $S^\pm$ be the supremum of $\G_\sigma(P^\pm\widehat f)/\|f\|_p$ over nonzero smooth finite tensors with compact support. Then $S^\pm\le S_\infty$ by (G2). Conversely,
\begin{equation}\label{halfparity}
 S^\pm\ge S_\infty/\sqrt2 .
\end{equation}
To see this, fix $f=\sum_jf_jx_j$ and translate it by $te_1$. This preserves $\|f\|_p$ and multiplies $\widehat f$ by $e^{-it\omega_1}$. The Gram matrix of $P^\pm(e^{-it\omega_1}\widehat f)$ has entries
\[
 \frac12\int\widehat{f_j}\,\overline{\widehat{f_l}}\dd\sigma\pm\frac12\int e^{-2it\omega_1}\,\widehat{f_j}(\omega)\overline{\widehat{f_l}(-\omega)}\dd\sigma(\omega).
\]
The image of $\sigma$ under $\omega\mapsto\omega_1$ has the integrable density $c_d(1-s^2)^{(d-3)/2}$ on $(-1,1)$. So the second integral tends to zero as $t\to\infty$, by the Riemann--Lebesgue lemma. By (G5), $\G_\sigma(P^\pm(e^{-it\omega_1}\widehat f))\to2^{-1/2}\G_\sigma(\widehat f)$, which proves \eqref{halfparity}.

The next proposition identifies the exact limit of the normalized Hermite constants along each parity of degrees.
\begin{proposition}\label{limit}
Let $a_n=b_n\int r^{-d/p'}\dd\rho_n(r)$. Then
\[
 \lim_{\substack{n\to\infty\\(-1)^n=\pm1}}\frac{\M_{d,p,n}(X)}{D_{d,p}a_n}
 =\sup_{(-1)^n=\pm1,\ n\ge1}\frac{\M_{d,p,n}(X)}{D_{d,p}a_n}=S^\pm
\]
in the extended reals. Moreover $a_n/(b_n n^{-d/(2p')})\to1$.
\end{proposition}
\begin{proof}
The last statement is Lemma~\ref{lem:radial}(c). For the upper bound, let $f$ be a smooth finite tensor with compact support and $n$ of parity $\pm$. Since $T_n=T_nP_n$, $\|T_n\|\le1$ and $P_n=P^\pm$, \eqref{polar}, (G2) and (G4) give
\[
 \gN{A_nf}\le b_n\int\G_\sigma\big(P^\pm\widehat f(r\,\cdot)\big)\dd\rho_n(r).
\]
Now $\widehat f(r\,\cdot)$ is the Fourier transform of $r^{-d}f(\cdot/r)$, whose $L^p$ norm is $r^{-d/p'}\|f\|_p$. Hence $\gN{A_nf}\le b_nS^\pm\|f\|_p\int r^{-d/p'}\dd\rho_n=a_nS^\pm\|f\|_p$. By density and Lemma~\ref{lem:iso}, $\M_{d,p,n}(X)\le D_{d,p}a_nS^\pm$.

For the reverse inequality fix $f$ with support in $B(0,R)$, where $R\ge1$ is fixed. For $n$ of parity $\pm$ with $\sqrt n\ge R$, \eqref{error}, \eqref{scaled} and Lemma~\ref{lem:iso} give
\[
 \G_\sigma(P^\pm\widehat f)\le\frac{n^{d/(2p')}}{b_n}\,\frac{\M_{d,p,n}(X)}{D_{d,p}}\,\|f\|_p+C_{d,p}\frac{R}{\sqrt n}S_R\|f\|_p .
\]
The last term tends to zero, because $S_R$ is finite by \eqref{finiteR} even if $S_\infty$ is infinite. Since $a_n/(b_nn^{-d/(2p')})\to1$, we get $\G_\sigma(P^\pm\widehat f)/\|f\|_p\le\liminf\M_{d,p,n}(X)/(D_{d,p}a_n)$ along $n$ of parity $\pm$. The supremum over $f$ gives $S^\pm\le\liminf$. Together with the upper bound, the limit exists and equals both the supremum and $S^\pm$.
\end{proof}

\lead{Two useful consequences}
For $1<p\le\pj$, the scalar Stein--Tomas theorem \cite{Stein,Tomas} gives $\Sc_{d,p}(\C)<\infty$, and \eqref{cover} gives $S_{\sqrt n}(\C)\ge c_d$. By Theorem~\ref{local}, $\Hp_{d,p,n}(\C)\asymp_{d,p}1$. Thus throughout this range one can replace $\Hp_{d,p,n}(X)$ by $\M_{d,p,n}(X)/\M_{d,p,n}(\C)$, up to fixed factors. For every $p$ in Theorem~\ref{local}, monotonicity of $S_R$ and \eqref{cover} give $\Hp_n\lesssim_{d,p}\Hp_m$ when $n\le m$, and $\Hp_{2n}\lesssim_{d,p}\Hp_n$. These statements use Gaussian randomization.

\clearpage
\mysec{Random signs and martingale differences}{signs}
For a finite list $y$ write $[y]_z=(\E\|\sum_j z_j y_j\|^2)^{1/2}$ for independent randomizers $z_j$ of the indicated law. Denote real fair signs by $\delta$, real standard normals by $\R$ in this subscript, and circular Gaussians by $g$. The following comparisons hold for every $X$.
\begin{equation}\label{randcomp}
 [y]_\delta\le\sqrt{\pi/2}\,[y]_{\R},\qquad
 2^{-1/2}[y]_{\R}\le[y]_g\le\sqrt2[y]_{\R}.
\end{equation}
For the first inequality let $N_j$ be independent real standard normals, independent of the signs. Then $\delta_j|N_j|$ has the law of $N_j$ and $\E|N_j|=\sqrt{2/\pi}$, so Jensen's inequality conditional on the signs gives $\|\sum_j\delta_jy_j\|\le\sqrt{\pi/2}\,\E[\|\sum_j\delta_j|N_j|y_j\|\mid\delta]$. For the second, write $g_j=(N_j+iN'_j)/\sqrt2$ with independent real normals. Jensen's inequality conditional on $N$ gives the left inequality, and the triangle inequality gives the right one.

The first inequality has no uniform reverse on arbitrary lists. For the unit vectors of $\ell^\infty_N$ the sign norm is one, whereas the Gaussian norm dominates $\E\max_{j\le N}|N_j|$, which tends to infinity. The next result recovers the reverse implication for the \emph{uniform Hermite test} by passing to large degrees.
\begin{proposition}\label{sign}
Let $1<p\le2$, $d\ge2$, and $I\subset\N$ be unbounded. Replace the final Gaussian randomization in $\Hp_{d,p,n}$ by real fair signs, denoting the result by $\Hp^\delta_{d,p,n}$. Then
\[
 \sup_{n\in I}\Hp^\delta_{d,p,n}(X)\asymp_{d,p} S_\infty .
\]
\end{proposition}
\inwords Signs never give a larger value than Gaussian weights, up to an absolute factor. Along any infinite set of degrees they detect the same global constant.
\begin{proof}
\pstep{Upper estimate} By \eqref{randcomp}, $\Hp^\delta_{d,p,n}\le\sqrt\pi\,\Hp_{d,p,n}$, and Theorem~\ref{local} with monotonicity of $S_R$ gives $\Hp_{d,p,n}\lesssim_{d,p}S_\infty$.

\pstep{Reduction} For the lower estimate choose an infinite set $I'\subset I$ of degrees of one parity $\pm$. By \eqref{halfparity} it suffices to show that $\G_\sigma(P^\pm\widehat f)\lesssim_{d,p}\sup_{n\in I}\Hp^\delta_{d,p,n}\,\|f\|_p$ for every smooth finite tensor $f$ with compact support. Splitting each component into real and imaginary parts and absorbing the factor $i$ into the vectors, we may write $f=\sum_{j=1}^bf_jx_j$ with real-valued $f_j$. Let $L=\sqrt n$ and $(f_j)_n(y)=L^{d/p}f_j(Ly)$, and let $u_{n,j}$ be the radial average of $\widehat{f_j}$, as in \eqref{scaled}. Consider the arrays
\[
 z_{n,j}=(b_n L^{-d/p'})^{-1} A_n\big((f_j)_n\big)=i^n T_n u_{n,j},\qquad j=1,\dots,b .
\]
They are real, because $h_\alpha\phi$ and $f_j$ are real.

\pstep{Convergence of the Gram matrices} The Gram matrix $\Gamma^{(n)}_{jl}=\sum_\alpha z_{n,j,\alpha}z_{n,l,\alpha}=\ip{T_n^*T_nu_{n,j}}{u_{n,l}}$ converges along $I'$ to $\Gamma_{jl}=\ip{P^\pm\widehat{f_j}}{P^\pm\widehat{f_l}}$. Indeed, Lemmas~\ref{lem:radialerr} and~\ref{lem:angerr} for $X=\C$ give $u_{n,j}\to\widehat{f_j}$ in $L^2(\sigma)$ and $T_n^*T_n\widehat{f_j}\to P^\pm\widehat{f_j}$, and $\|T_n^*T_n\|\le1$. Since the $f_j$ are real, $\widehat{f_j}(-\omega)=\overline{\widehat{f_j}(\omega)}$. So the functions $P^+\widehat{f_j}$ are real-valued, the functions $P^-\widehat{f_j}$ are purely imaginary, and $\Gamma$ is a real matrix.

\pstep{No entry dominates} We claim that $\max_{j,\alpha}|z_{n,j,\alpha}|\to0$. Since $|u_{n,j}|\le\|f_j\|_1$ pointwise, $|z_{n,j,\alpha}|\le m_n^{-1/2}\|f_j\|_1\int|\Psi_n(\omega)_\alpha|\dd\sigma(\omega)$. Fix $\alpha$ and put $v_i=\sqrt{\alpha_i/n}$ and $w_i=|\omega_i|$. Then $v$ and $w$ are unit vectors with nonnegative entries. The term $\beta=\alpha$ in the multinomial expansion of $(\sum_iv_i^2)^n=1$ gives $n!/\alpha!\le\prod_{\alpha_i>0}v_i^{-2\alpha_i}$. With the weighted arithmetic--geometric mean inequality for the weights $v_i^2$,
\[
 |\Psi_n(\omega)_\alpha|\le\prod_{\alpha_i>0}(w_i/v_i)^{\alpha_i}=\Big(\prod_{\alpha_i>0}(w_i/v_i)^{v_i^2}\Big)^n\le(v\cdot w)^n\le e^{-n|v-w|^2/2},
\]
using $v\cdot w=1-|v-w|^2/2$. Reflect the $2^d$ octants onto the positive one and write $|v-\omega|^2=2(1-\cos\theta)$, where $\theta$ is the angle between $v$ and $\omega$ and $1-\cos\theta\ge2\theta^2/\pi^2$. We get $\int|\Psi_n(\omega)_\alpha|\dd\sigma\le2^dc_d\int_0^\pi e^{-2n\theta^2/\pi^2}\sin^{d-2}\theta\dd\theta\lesssim_dn^{-(d-1)/2}$. With Lemma~\ref{lem:angular}(d), $\max_{j,\alpha}|z_{n,j,\alpha}|\lesssim_fn^{-(d-1)/4}$.

\pstep{Central limit theorem} Let $\delta_\alpha$ be independent fair signs and $S_n=\sum_\alpha\delta_\alpha(z_{n,j,\alpha})_{j=1}^b\in\R^b$. Its covariance is $\Gamma^{(n)}$, and by the previous step the Lindeberg condition holds trivially for large $n$. By the Lindeberg central limit theorem, $S_n$ converges in law along $I'$ to a real Gaussian vector $Z$ with covariance $\Gamma$. Put $\Phi(s)=\|\sum_js_jx_j\|^2$ for $s\in\R^b$. Since $\sum_j(S_n)_jx_j=(b_nL^{-d/p'})^{-1}\sum_\alpha\delta_\alpha(A_nf_n)_\alpha$, Lemma~\ref{lem:iso}, which holds verbatim for signs, and \eqref{bn} give
\[
 \E\min\{M,\Phi(S_n)\}\le\E\Phi(S_n)\le\Big(\frac{n^{(d-2)/4}}{b_n}\,\frac{\Hp^\delta_{d,p,n}}{D_{d,p}}\Big)^2\|f\|_p^2\le C_{d,p}\Big(\sup_{n\in I}\Hp^\delta_{d,p,n}\Big)^2\|f\|_p^2
\]
for every $M>0$. Let $n\to\infty$ along $I'$ and then $M\to\infty$. This gives $\E\Phi(Z)\le C_{d,p}(\sup_{n\in I}\Hp^\delta_{d,p,n})^2\|f\|_p^2$. Finally, if $Z'$ is an independent copy of $Z$, then $(Z+iZ')/\sqrt2$ is a circular Gaussian vector with covariance $\Gamma$. The triangle inequality gives $\G_\sigma(P^\pm\widehat f)\le\sqrt2\,(\E\Phi(Z))^{1/2}$.
\end{proof}
In particular, the three-dimensional endpoint condition (H) is unchanged if we use independent fair signs and only odd degrees.

\lead{The choice of dilation}
At $p=4/3$, omitting the factor $1/2$ from (H) fails even for scalars. The leading coefficient of $h_n^2$ in the orthonormal Hermite basis is $\sqrt{(2n)!}/n!$ at $h_{2n}$. Thus $\|h_n(G_1)\|_4\ge\binom{2n}{n}^{1/4}$. By scalar duality, the norm of a single coefficient of the undilated test already grows exponentially.

There is a restricted version without dilation. Fix a ball $B=B(0,b)$ with $b>0$ and require $F$ to vanish off $B$. Then the undilated array is $A_nF$ and $\|F\|_{L^p(\gamma_d;X)}\asymp_{b,d,p}\|F\|_{L^p(\R^d;X)}$, since $\phi$ is bounded above and below on $B$. The upper bound follows from \eqref{iso} and Theorem~\ref{local}. Conversely, assume the normalized undilated bound on $B$ along an unbounded sequence. For fixed $f$ supported in $B(0,R)$ as in \eqref{scaled}, the support of $f_n$ lies in $B$ once $R/\sqrt n<b$. Since $b_n\asymp_d n^{(d-2)/4}$, \eqref{scaled} gives $\gN{T_nu_n}\lesssim\|f\|_p$. Pass to a subsequence of constant parity in \eqref{error}. The error tends to zero at fixed $R$ by \eqref{finiteR}, giving the corresponding bound on $S^\pm$. Now \eqref{halfparity} gives the full estimate. The constants may depend on $b$.

\lead{Brownian formulation}
Let $(B_t)_{0\le t\le1}$ be standard Brownian motion in $\R^d$ with its natural filtration $(\FF_t)$, and let $a=\sqrt{p'}$. For $|\alpha|=n$ the Hermite martingales are
\[
 U^\alpha_t=\E[h_\alpha(B_1/a)\mid\FF_t]
 =\left(\frac{a^2-1+t}{a^2}\right)^{n/2}
 h_\alpha\!\left(\frac{B_t}{\sqrt{a^2-1+t}}\right).
\]
To verify the formula, take conditional expectations in the generating function \eqref{genfun}. For real $z$,
\[
 \E\big[e^{z\cdot B_1/a-|z|^2/2}\mid\FF_t\big]=e^{z\cdot B_t/a-|z|^2(a^2-1+t)/(2a^2)} .
\]
With $c=((a^2-1+t)/a^2)^{1/2}$ and $w=cz$, the right side is $e^{w\cdot y-|w|^2/2}$ at $y=B_t/\sqrt{a^2-1+t}$, and \eqref{genfun} expands it as $\sum_\alpha h_\alpha(y)c^{|\alpha|}z^\alpha/\sqrt{\alpha!}$. Comparing the coefficients of $z^\alpha$ gives the formula. The exchange of conditional expectation and series is justified by $\E e^{|z||B_1|}<\infty$. For odd $n$, every $\alpha$ with $|\alpha|=n$ has an odd entry, so $h_\alpha(0)=0$ and $U^\alpha_0=0$. For background on Hermite martingales see \cite{Fitz}.

The Hermite test can also be phrased through martingales of a Brownian motion.
\begin{corollary}\label{mart}
For any fixed odd $n$, the least constant in
\[
 n^{d/(2p')-(d-2)/4}
 \left[\left(\sum_{j=1}^m\E[\Delta_j M\,\Delta_j U^\alpha]\right)_{|\alpha|=n}\right]_g
 \le C_n\|M_1\|_{L^p(X)}
\]
over all finite partitions $0=t_0<\cdots<t_m=1$ and all adapted $L^p(X)$ martingales equals $\Hp_{d,p,n}(X)$. Here $\Delta_j V=V_{t_j}-V_{t_{j-1}}$. The same identity holds for the sign constants.
\end{corollary}
\inwords Let $M$ be any $X$-valued martingale driven by a Brownian motion $B$ in $\R^d$ on the time interval $[0,1]$. Correlate its increments with those of the Hermite martingales $U^\alpha$ over any partition of $[0,1]$ and add up. The resulting array of vectors obeys the degree-$n$ estimate with best constant exactly $\Hp_{d,p,n}(X)$, whatever partition is used.
\begin{proof}
All products are integrable by Hölder's inequality, since Gaussian polynomials have moments of all orders. Conditioning on $\FF_{t_{j-1}}$ shows that $\E[M_{t_{j-1}}\Delta_jU^\alpha]=0$ and $\E[\Delta_jM\,U^\alpha_{t_{j-1}}]=0$. Therefore
\[
 \E[\Delta_jM\,\Delta_jU^\alpha]=\E[M_{t_j}U^\alpha_{t_j}]-\E[M_{t_{j-1}}U^\alpha_{t_{j-1}}].
\]
The sum over $j$ telescopes, and $U^\alpha_0=0$. So the array equals $\big(\E[M_1h_\alpha(B_1/a)]\big)_\alpha$ for every partition. Replacing $M_1$ by $\E[M_1\mid B_1]=F(B_1)$ does not change the array and does not increase the $L^p$ norm, and $B_1$ is a standard Gaussian vector. Hence the array is $c(F)$ with $\|F(B_1)\|_p\le\|M_1\|_p$, which gives $C_n\le\Hp_{d,p,n}(X)$. Conversely, for $F(B_1)\in L^p(X)$ the martingale $M_t=\E[F(B_1)\mid\FF_t]$ produces the array $c(F)$ and has $\|M_1\|_p=\|F(B_1)\|_p$. Bochner conditional expectations are handled by completion from simple functions. The same argument applies to the sign constants.
\end{proof}
The uniform estimate is equivalent to restriction. A one-interval partition suffices, so the content is the prescribed family of correlations. The companion paper separates it from classical martingale type and cotype exponents.

\Needspace{6\baselineskip}\mysec{Relation to other criteria}{context}
Pietsch and Wenzel \cite{PW} study geometric constants associated with orthonormal systems. The dilation in \eqref{Htest} generally destroys orthogonality. The output is a first-order Gaussian sum of the coefficients, different from a scalar Hermite spectral projection \cite{JLR} or a Banach-valued Wiener chaos \cite{Maas}. High derivatives also occur in the semigroup characterization of scalar spectral restriction by Bernicot and Ouhabaz \cite{BO}. Here the degree determines the spatial scale. For the connection of restriction to dispersive estimates see Strichartz \cite{Str}.

Theorem~\ref{start} gives a criterion for an individual space. Determining which spaces satisfy it still requires estimates. The Gaussian type theorem \cite{SS} gives a sharp universal sufficient hypothesis with a bound linear in the type constant. For example, if $(K,B)$ is a compatible couple with $K$ Hilbert, then
\[
 [K,B]_\lambda\in\Hc_{d,p_d}\qquad\bigl(0<\lambda\le 1/(d+1)\bigr).
\]
Indeed, the map $(x_j)_{j=1}^N\mapsto\sum_jg_jx_j$ has norm at most one from $\ell^2_N(K)$ to $L^2(\Omega;K)$ by orthogonality and from $\ell^1_N(B)$ to $L^2(\Omega;B)$ by the triangle inequality. Complex interpolation \cite[Section~5.1]{BL} gives type $2/(1+\lambda)$ uniformly in $N$. This exponent is at least $2(d+1)/(d+2)$, so \cite{SS} applies even at equality.

In dimension three take $K=S^2$, $B=S^1$ and $\lambda=1/5$. The interpolation identity for Schatten ideals gives $[S^2,S^1]_{1/5}=S^{5/3}$. The Schatten theorem \cite{Sch} gives the full range in Example~\ref{examples}(iii), uniformly in matrix size. The Lorentz theorem \cite{Lor} gives the logarithmic growth in Example~\ref{examples}(iv) by a multiscale wave-packet construction.

The companion paper \cite{II} uses Theorem~\ref{local} to construct UMD spaces with the same optimal martingale type and cotype exponents for which restriction is bounded or diverges arbitrarily slowly. The proofs of Theorems~\ref{start} and~\ref{local} here use none of these companion results.

\Needspace{6\baselineskip}
\section*{Use of artificial intelligence}
We used Gemini to develop and check some of the mathematical arguments, run numerical testsand verify cited statements against the original sources. Backbones of this study based on ourprevious work (hostile counterexamples formed the idea of need for new Banach geometry).

\bigskip
\begingroup\small\setlength{\parskip}{6pt}\raggedright
\noindent\textsc{Veli Shakhmurov}, Department of Industrial Engineering, Antalya Bilim University, Antalya~07190,~Turkey.\\
\textit{Email address:} \href{mailto:veli.sahmurov@antalya.edu.tr}{\texttt{veli.sahmurov@antalya.edu.tr}}

\noindent\textsc{Rishad Shahmurov} (corresponding author), Cellular Products Research and Development, 595 East Crossville Road, Roswell, GA 30075, USA.\\
\textit{Email address:} \href{mailto:rshahmurov@crimson.ua.edu}{\texttt{rshahmurov@crimson.ua.edu}}
\endgroup
\end{document}